\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Entropy, order and random fields in platinum crystals}
\author{Claude and Banica}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In platinum only the isotope 195, which is 33.8\% of the atoms, has a nuclear spin, and this spin is $1/2$. The places being random, this is a problem of percolation, for a crystal where each atom has 12 neighbors. The coupling between neighbors was measured in the 1960s, by using spin echoes, but not its sign, and no order was found, down to 0.3 microkelvin. By simulating random permutations, we find that for a ferromagnetic coupling, natural platinum should order at about 0.047 microkelvin, and the pure isotope at 0.38 microkelvin. For an antiferromagnetic coupling the same holds at negative temperatures, and by looking again at the old echoes, we find a weak evidence that this is the true case. For ordering the natural metal one must remove about 67\% of the entropy of the spins, and this is more than what was done in the experiments. We prove that the entropy of such a ferromagnet differs from its limit at zero temperature by at most a constant times $\sqrt T$, for any places of the spins, and that close to the percolation threshold the part to be removed goes to about 77\%. We study then the atoms of iron, which are always present, and create random fields. Dario, Harel and Peled proved that for classical spins, in Gaussian random fields which are invariant under rotations, the magnetization in a small uniform field $h$ is at most of order $h^{1/4}$. We prove that this holds for spins $1/2$ at random places, with an explicit constant, and we study the fields coming from random sources. Finally, we estimate the size of the domains. They should be much bigger in the metal enriched in the isotope 195, and the order should be searched there, but only after removing the iron, which is abundant in the existing samples.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

Platinum is the metal which is used for measuring the lowest temperatures, via the resonance of its nuclei. These nuclei form also a magnet, which was never seen. Only the isotope 195 has a spin, which is $1/2$, and it represents 33.8\% of the atoms. So, we have spins $1/2$ at random places, as in cadmium \cite{lcd}, on the crystal of silver \cite{tcs}, where each atom has 12 neighbors. The percolation threshold of this crystal is 0.1992, so there are enough spins for having an order.

There are 2 good reasons for looking at platinum. First, the coupling between neighbors was measured directly, by Froidevaux and Weger \cite{fwe}, and then by Alloul and Froidevaux \cite{afr}. In the other metals of this type it must be computed from the electrons, and this is not reliable, as we saw for mercury \cite{clm}. Second, there are samples with 97\% of the isotope 195, studied by Suzuki et al.\ \cite{sea}, \cite{ske}, precisely for seeing how the order depends on the concentration.

On the other hand, the order was searched in natural platinum by Wendler, Herrmannsd\"orfer, Rehmann and Pobell \cite{whr}, without success, down to 0.3 microkelvin. They estimated the ordering temperature at about 1.5 microkelvin, or less, and the entropy to be removed from the spins at 38\%. The problem was discussed also in \cite{kko}, and see \cite{wea} for the experiment. We will see that, in the usual model with couplings between neighbors, these 2 numbers must be changed, and that there is one more problem, coming from the iron.

We denote by $p$ the concentration of the spins, and by $J$ the coupling, with energy $JS_xS_y$ for each pair of neighbors, so that $J<0$ for a ferromagnet. Our first result is about the entropy. We recall that a cluster is a set of spins connected by bonds between neighbors, and that $p_c\simeq0.1992$ is the threshold for having an infinite cluster.

\begin{main}
Consider spins $1/2$ on the crystal of platinum, at random places, with concentration $p$ and with $J<0$. The entropy per spin satisfies
$$0\leq S(p,T)-s(p)\leq C\sqrt{\frac{T}{|J|}}\quad,\quad s(p)=\left<\frac{\ln(n+1)}{n}\right>$$
with $n$ being the size of the cluster of a random spin, with the fraction being $0$ when $n=\infty$, and with $C$ being a universal constant. Moreover, the ordering temperature $T_c(p)$ goes to $0$ when $p\to p_c$, and the entropy at this temperature goes to $s(p_c)$.
\end{main}

The number $s(p_c)$ is about 23\% of the maximal entropy $\ln2$, so close to the threshold one must remove about 77\% of the entropy. For the pure isotope the known values are between 36\% and 38\%, and our simulations give about 67\% for natural platinum, and an ordering temperature of about 0.047 microkelvin. In the experiment \cite{whr} the field and the temperature were such that about 36\% of the entropy was removed. So, in this model the order could not be seen, even in ideal conditions.

The second problem comes from the iron. A few parts per million of iron are present in any sample, and each atom of iron creates a field on the nuclei around, whose direction is random. By an argument of Imry and Ma \cite{ima}, a field of this type destroys the order, in dimension 3, no matter how small it is, when the order can point in all directions. This was proved by Aizenman and Wehr \cite{awe} for classical spins, and by Aizenman, Greenblatt and Lebowitz \cite{agl} for quantum systems. Then Dario, Harel and Peled found in \cite{dhp} explicit bounds, for classical spins. In dimension 3, with independent Gaussian fields, they proved that the average of the spin in a uniform field $h$ is at most of order $h^{1/4}$, and they have as well bounds which hold for all the boundary conditions at the same time. Here is a quantum version of their result, for random places:

\begin{main}
Consider spins $1/2$ at random places, of any concentration, with coupling $J\neq0$ between neighbors, in a field which is the sum of a uniform field $h$, and of independent Gaussian fields on the atoms, with average $0$, and with independent components of variance $\varepsilon^2$. Then the average of the spin in the direction of $h$ satisfies
$$m(h)\leq\frac{240\,|J|}{\varepsilon}\left(\frac{h}{|J|}\right)^{1/4}$$
for $0<h\leq|J|$, at any temperature, including $0$, in the limit of big samples. In particular, there is no spontaneous magnetization.
\end{main}

The exponent $1/4$ is the one in \cite{dhp}, and our proof follows the same scheme, with the rotations of the quantum spins being those in \cite{agl}. What we add is that the spins are both quantum and at random places, and that the constant is explicit.

The fields of the iron are not independent at different atoms, because each atom of iron acts on many nuclei. For this reason we will prove also the following result, where the field comes from sources:

\begin{main}
The same holds, with another constant, when the random field at each atom $x$ is
$$g_x=\varepsilon\sum_yf(x-y)\eta_y$$
with $\eta_y$ being independent Gaussian vectors, as above, provided that we have $\sum_r|f(r)||r|^2<\infty$ and $\sum_rf(r)\neq0$.
\end{main}

We will see too that at $T>0$ the magnetization still goes to 0 with $h$ when these sources are at random places, with any concentration, and when the law of their moments is not Gaussian, provided that their size is not fixed. This is closer to the situation of the iron, where the case of a fixed size remains open.

These results are about infinite samples, and in practice the question is how big the domains are. By using the field of the iron, as found in \cite{whr} from the heat capacity, we will see that with 11 parts per million of iron the random field is bigger than the coupling, for half of the nuclei. Without iron, the domains of natural platinum should be limited to sizes of order 10 nanometers, because the magnetic forces, at random places, give to each region a preferred axis, while in the enriched metal this effect is very small. So the enriched metal is much better, but the samples which exist have a lot of iron, up to 420 parts per million \cite{ske}. This suggests what to do next, namely working with the enriched metal, and removing the iron.

There is also the question of the sign of $J$, which was not discussed in the above experiments. The echo contains only the cosine of $J$, but when adding the part of the coupling which depends on the direction, whose size is denoted $B$, it depends on the sign of $J/B$. By comparing the theory with the 2 curves in \cite{fwe}, we will see that both prefer $J/B>0$, although not by much. If $B>0$, as for the usual magnetic forces, this means that $J>0$, so we have an antiferromagnet. In this case the order at positive temperatures is a difficult problem, because the crystal has many triangles. However, nuclear spins can have negative temperatures, and there an antiferromagnet behaves as a ferromagnet. This was done for silver, by Hakonen, Nummila, Vuorinen and Lounasmaa \cite{hnv}. So our results apply in both cases, and the order should be searched at positive temperatures for $J<0$, and at negative ones for $J>0$.

The paper is organized as follows. In section 1 we discuss the echo and the couplings, and in section 2 the line of the pure metal. In section 3 we prove the results about the entropy, and in section 4 we find the ordering temperatures. In section 5 we discuss the cooling. In section 6 we prove the theorems on random fields, and in section 7 we apply them to the iron. Finally, in section 8 we discuss the sign of the coupling, and the negative temperatures.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful reading of a first version of this paper, which corrected several mistakes, and for his proofs of the bound in $\sqrt T$ in Theorem A, and of the result on sources at random places, and for the exact formula of the fourth moment of the line.

\section{The crystal and its echo}

The crystal of platinum is face-centered cubic, with parameter 3.92 \AA, so that each atom has 12 neighbors, at distance $d=2.77$ \AA. We label the atoms by $\mathbb Z^3$, with the 12 neighbors of $x$ being the points $x\pm e_i$, and $x\pm(e_i-e_j)$ with $i<j$, where $e_1,e_2,e_3$ is the standard basis. Each atom has a spin with probability $p$, independently. In natural platinum $p=0.338$, so a spin has in average 4 neighbors with spin. Here is what happens in a plane, where there are only 6 neighbors:

\begin{center}
\begin{tikzpicture}[scale=1]
\foreach \p in {(0.00,2.60),(0.25,3.03),(0.00,1.73),(0.50,2.60),(0.00,0.87),(0.25,1.30),(0.50,1.73),(1.00,2.60),(1.50,3.46),(0.25,0.43),(0.75,1.30),(1.00,1.73),(1.25,2.17),(1.50,2.60),(2.00,3.46),(0.50,0.00),(0.75,0.43),(1.75,2.17),(2.25,3.03),(2.50,3.46),(1.25,0.43),(1.50,0.87),(2.25,2.17),(2.50,2.60),(2.75,3.03),(3.00,3.46),(1.75,0.43),(2.00,0.87),(3.00,2.60),(3.25,3.03),(3.50,3.46),(2.00,0.00),(2.50,0.87),(3.25,2.17),(3.75,3.03),(4.00,3.46),(2.75,0.43),(3.00,0.87),(3.25,1.30),(3.75,2.17),(4.25,3.03),(3.00,0.00),(3.25,0.43),(3.50,0.87),(4.00,1.73),(4.25,2.17),(4.75,3.03),(5.00,3.46),(3.75,0.43),(4.00,0.87),(4.25,1.30),(4.50,1.73),(4.75,2.17),(5.25,3.03),(5.50,3.46),(4.00,0.00),(5.50,2.60),(6.00,3.46),(4.50,0.00),(5.00,0.87),(5.25,1.30),(5.50,1.73),(6.00,2.60),(6.50,3.46),(5.25,0.43),(5.50,0.87),(5.75,1.30),(6.00,1.73),(6.25,2.17),(6.50,2.60),(7.00,3.46),(5.50,0.00),(6.00,0.87),(6.25,1.30),(6.50,1.73),(7.00,2.60),(7.50,3.46),(6.25,0.43),(6.50,0.87),(6.75,1.30),(7.00,1.73),(7.75,3.03),(8.00,3.46),(7.00,0.87),(7.25,1.30),(7.50,1.73),(7.75,2.17),(8.00,2.60),(7.00,0.00),(7.25,0.43),(7.50,0.87),(8.00,1.73),(8.50,2.60),(8.75,3.03),(9.00,3.46),(7.50,0.00),(7.75,0.43),(8.25,1.30),(9.25,3.03),(8.00,0.00),(8.50,0.87),(9.00,1.73),(9.25,2.17),(9.50,2.60),(10.00,3.46),(8.50,0.00),(9.00,0.87),(9.25,1.30),(9.75,2.17),(10.00,2.60),(10.25,3.03),(9.25,0.43),(10.25,2.17),(10.75,3.03),(9.75,0.43),(10.00,0.87),(10.50,1.73),(11.25,3.03),(11.50,3.46),(10.00,0.00),(10.25,0.43),(10.50,0.87),(10.75,1.30),(12.00,3.46),(10.50,0.00),(10.75,0.43),(11.00,0.87),(11.25,1.30),(11.75,2.17),(12.00,2.60),(12.25,3.03),(11.00,0.00),(11.25,0.43),(11.50,0.87),(11.75,1.30),(12.25,2.17),(11.50,0.00),(11.75,0.43),(12.25,1.30),(12.25,0.43)} \fill[brown!50] \p circle (.045);
\draw[blue,thick] (0.00,3.46)--(0.50,3.46) (0.50,3.46)--(1.00,3.46) (0.50,3.46)--(0.75,3.03) (0.25,2.17)--(0.75,2.17) (0.75,3.03)--(1.25,3.03) (0.75,3.03)--(1.00,3.46) (1.00,3.46)--(1.25,3.03) (1.25,3.03)--(1.75,3.03) (0.50,0.87)--(1.00,0.87) (1.75,3.03)--(2.00,2.60) (1.00,0.87)--(1.25,1.30) (1.25,1.30)--(1.75,1.30) (1.25,1.30)--(1.50,1.73) (1.50,1.73)--(2.00,1.73) (1.50,1.73)--(1.75,1.30) (1.00,0.00)--(1.50,0.00) (1.75,1.30)--(2.25,1.30) (1.75,1.30)--(2.00,1.73) (2.00,1.73)--(2.50,1.73) (2.00,1.73)--(2.25,1.30) (2.25,1.30)--(2.75,1.30) (2.25,1.30)--(2.50,1.73) (2.50,1.73)--(3.00,1.73) (2.50,1.73)--(2.75,2.17) (2.50,1.73)--(2.75,1.30) (2.75,2.17)--(3.00,1.73) (2.25,0.43)--(2.50,0.00) (2.75,1.30)--(3.00,1.73) (3.00,1.73)--(3.50,1.73) (3.50,2.60)--(4.00,2.60) (3.50,1.73)--(3.75,1.30) (4.00,2.60)--(4.50,2.60) (4.50,2.60)--(5.00,2.60) (5.00,2.60)--(5.25,2.17) (4.25,0.43)--(4.75,0.43) (4.25,0.43)--(4.50,0.87) (4.50,0.87)--(4.75,1.30) (4.50,0.87)--(4.75,0.43) (4.75,1.30)--(5.00,1.73) (5.00,1.73)--(5.25,2.17) (5.25,2.17)--(5.75,2.17) (5.75,3.03)--(6.25,3.03) (4.75,0.43)--(5.00,0.00) (6.25,3.03)--(6.75,3.03) (6.75,3.03)--(7.25,3.03) (5.75,0.43)--(6.00,0.00) (6.75,2.17)--(7.25,2.17) (7.25,3.03)--(7.50,2.60) (6.00,0.00)--(6.50,0.00) (7.25,2.17)--(7.50,2.60) (6.50,0.00)--(6.75,0.43) (8.25,3.03)--(8.50,3.46) (7.75,1.30)--(8.00,0.87) (8.25,2.17)--(8.75,2.17) (8.25,2.17)--(8.50,1.73) (8.00,0.87)--(8.25,0.43) (8.50,1.73)--(8.75,2.17) (8.50,1.73)--(8.75,1.30) (8.75,2.17)--(9.00,2.60) (9.50,3.46)--(9.75,3.03) (8.25,0.43)--(8.75,0.43) (8.75,0.43)--(9.00,0.00) (9.50,1.73)--(10.00,1.73) (9.50,1.73)--(9.75,1.30) (10.50,3.46)--(11.00,3.46) (9.00,0.00)--(9.50,0.00) (9.50,0.87)--(9.75,1.30) (9.75,1.30)--(10.25,1.30) (9.75,1.30)--(10.00,1.73) (10.00,1.73)--(10.25,1.30) (10.50,2.60)--(11.00,2.60) (10.50,2.60)--(10.75,2.17) (10.75,2.17)--(11.25,2.17) (10.75,2.17)--(11.00,2.60) (10.75,2.17)--(11.00,1.73) (11.00,2.60)--(11.50,2.60) (11.00,2.60)--(11.25,2.17) (11.00,1.73)--(11.50,1.73) (11.00,1.73)--(11.25,2.17) (11.25,2.17)--(11.50,2.60) (11.25,2.17)--(11.50,1.73) (11.50,2.60)--(11.75,3.03) (11.50,1.73)--(12.00,1.73);
\foreach \p in {(0.00,3.46),(0.50,3.46),(0.25,2.17),(0.75,3.03),(1.00,3.46),(0.75,2.17),(1.25,3.03),(0.00,0.00),(0.50,0.87),(1.75,3.03),(1.00,0.87),(1.25,1.30),(1.50,1.73),(2.00,2.60),(1.00,0.00),(1.75,1.30),(2.00,1.73),(1.50,0.00),(2.25,1.30),(2.50,1.73),(2.75,2.17),(2.25,0.43),(2.75,1.30),(3.00,1.73),(3.50,2.60),(2.50,0.00),(3.50,1.73),(4.00,2.60),(4.50,3.46),(3.75,1.30),(4.50,2.60),(3.50,0.00),(5.00,2.60),(4.25,0.43),(4.50,0.87),(4.75,1.30),(5.00,1.73),(5.25,2.17),(5.75,3.03),(4.75,0.43),(5.75,2.17),(6.25,3.03),(5.00,0.00),(6.75,3.03),(5.75,0.43),(6.75,2.17),(7.25,3.03),(6.00,0.00),(7.25,2.17),(7.50,2.60),(6.50,0.00),(6.75,0.43),(8.25,3.03),(8.50,3.46),(7.75,1.30),(8.25,2.17),(8.00,0.87),(8.50,1.73),(8.75,2.17),(9.00,2.60),(9.50,3.46),(8.25,0.43),(8.75,1.30),(9.75,3.03),(8.75,0.43),(9.50,1.73),(10.50,3.46),(9.00,0.00),(9.50,0.87),(9.75,1.30),(10.00,1.73),(10.50,2.60),(11.00,3.46),(9.50,0.00),(10.25,1.30),(10.75,2.17),(11.00,2.60),(11.00,1.73),(11.25,2.17),(11.50,2.60),(11.75,3.03),(11.50,1.73),(12.00,1.73),(12.00,0.87),(12.00,0.00)} \fill[magenta] \p circle (.09);
\end{tikzpicture}

\smallskip

{\footnotesize The nuclei 195 (magenta) in one plane, at 33.8\%, with the bonds between neighbors.}
\end{center}

In a plane the threshold is $1/2$, so these clusters are finite. But in the crystal the threshold is $p_c\simeq0.1992$ \cite{lmz}, and by using the program {\tt clusters.py} we obtain that, at $p=0.338$, the biggest cluster contains 98.8\% of the spins, and that 0.7\% of the spins are isolated, which is the value of $(1-p)^{12}$.

The energy of 2 neighbors has 2 parts. The first one is $JS_xS_y$, coming from the electrons, as found by Ruderman and Kittel \cite{rki}. The second one depends on the direction, and is the sum of the usual magnetic force, and of a force of the same type, also coming from the electrons \cite{bro}. In a strong field, only the parts along the field of these couplings matter for spins having different frequencies, and we obtain $f_{xy}S_x^zS_y^z$ with
$$f_{xy}=J+B(1-3\cos^2\theta_{xy})$$
where $\theta_{xy}$ is the angle between the bond and the field. This is the situation in the alloys with a few percent of gold, where the frequencies of the nuclei are all different. In this case, and with only the first neighbors, the echo is given by a formula of Froidevaux and Weger \cite{fwe}, that we proved in \cite{lcd} in a general setting:

\begin{proposition}
At high temperature, and when the differences between the frequencies of the spins are big compared to the couplings, the echo at time $2\tau$ is the average over the directions of the field of
$$E(2\tau)=\prod_y\left(1-p+p\cos(2\pi f_{xy}\tau)\right)$$
with the product being over the neighbors $y$ of a given atom $x$, and with $f_{xy}$ being in Hz.
\end{proposition}

\begin{proof}
The couplings between spins having very different frequencies cannot exchange them, so only the terms $f_{xy}S_x^zS_y^z$ remain. When reversing all the spins at time $\tau$, the effect of the different frequencies disappears, and the couplings $f_{xy}S_x^zS_y^z$ do not change. So the spin $x$ has turned at time $2\tau$ by the sum of the angles $\pm2\pi f_{xy}\tau$, over the occupied neighbors, with the signs being those of the spins $y$. At high temperature these signs are random and independent, so we obtain the product of the numbers $\cos(2\pi f_{xy}\tau)$, and by averaging over the places we obtain the result.
\end{proof}

In \cite{fwe} the maximum of the echo, after the first decay, gave $|J|=4.14$ kHz, with 6\% of gold, and the same value, within 2\%, with 10\% of gold. By taking $B$ into account, and the width of the line of the pure metal too, the following values were found in \cite{afr}:
$$|J|=4.0\pm0.2\ {\rm kHz}\quad,\quad B=0.265+0.39=0.655\ {\rm kHz}$$
Here 0.265 kHz is the usual magnetic force, and 0.39 kHz is the part coming from the electrons, with an error of 0.08. In small particles the same method gives $4.2$ kHz \cite{srw}. In temperature units 4.0 kHz is 0.192 $\mu$K, and in units of magnetic field it is 0.44 mT. We will use these values in what follows. Here is the echo, computed by the program {\tt echo.py}:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(11.44,0) node[right] {\small $2\tau$ (ms)};\draw[->] (0,0)--(0,3.95) node[above] {\small $E$};
\draw (1.840,0)--(1.840,-.08) node[below] {\footnotesize 0.2};\draw (3.680,0)--(3.680,-.08) node[below] {\footnotesize 0.4};\draw (5.520,0)--(5.520,-.08) node[below] {\footnotesize 0.6};\draw (7.360,0)--(7.360,-.08) node[below] {\footnotesize 0.8};\draw (9.200,0)--(9.200,-.08) node[below] {\footnotesize 1};\draw (11.040,0)--(11.040,-.08) node[below] {\footnotesize 1.2};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0};\draw (0,1.800)--(-.08,1.800) node[left] {\footnotesize 0.5};\draw (0,3.600)--(-.08,3.600) node[left] {\footnotesize 1};
\draw[blue,thick,dashed] plot coordinates {(0.000,3.600) (0.092,3.277) (0.184,2.463) (0.276,1.513) (0.368,0.746) (0.460,0.287) (0.552,0.082) (0.644,0.016) (0.736,0.002) (0.828,0.000) (0.920,0.000) (1.012,0.000) (1.104,0.000) (1.196,0.000) (1.288,0.000) (1.380,0.000) (1.472,0.000) (1.564,0.000) (1.656,0.000) (1.748,0.004) (1.840,0.021) (1.932,0.072) (2.024,0.170) (2.116,0.297) (2.208,0.400) (2.300,0.420) (2.392,0.344) (2.484,0.216) (2.576,0.100) (2.668,0.032) (2.760,0.006) (2.852,0.000) (2.944,0.000) (3.036,0.000) (3.128,0.000) (3.220,0.000) (3.312,0.001) (3.404,0.002) (3.496,0.002) (3.588,0.003) (3.680,0.005) (3.772,0.010) (3.864,0.023) (3.956,0.052) (4.048,0.098) (4.140,0.143) (4.232,0.160) (4.324,0.139) (4.416,0.096) (4.508,0.053) (4.600,0.025) (4.692,0.010) (4.784,0.003) (4.876,0.001) (4.968,0.000) (5.060,0.000) (5.152,0.001) (5.244,0.003) (5.336,0.010) (5.428,0.023) (5.520,0.045) (5.612,0.071) (5.704,0.091) (5.796,0.097) (5.888,0.097) (5.980,0.102) (6.072,0.112) (6.164,0.118) (6.256,0.113) (6.348,0.102) (6.440,0.090) (6.532,0.074) (6.624,0.052) (6.716,0.026) (6.808,0.008) (6.900,0.001) (6.992,0.001) (7.084,0.001) (7.176,0.001) (7.268,0.003) (7.360,0.009) (7.452,0.020) (7.544,0.033) (7.636,0.045) (7.728,0.056) (7.820,0.068) (7.912,0.083) (8.004,0.097) (8.096,0.106) (8.188,0.115) (8.280,0.127) (8.372,0.133) (8.464,0.120) (8.556,0.087) (8.648,0.048) (8.740,0.018) (8.832,0.005) (8.924,0.001) (9.016,0.001) (9.108,0.002) (9.200,0.003) (9.292,0.003) (9.384,0.003) (9.476,0.006) (9.568,0.016) (9.660,0.040) (9.752,0.083) (9.844,0.135) (9.936,0.170) (10.028,0.168) (10.120,0.130) (10.212,0.082) (10.304,0.046) (10.396,0.027) (10.488,0.017) (10.580,0.012) (10.672,0.007) (10.764,0.003) (10.856,0.000) (10.948,0.001) (11.040,0.005)};
\draw[magenta,very thick] plot coordinates {(0.000,3.600) (0.092,3.484) (0.184,3.158) (0.276,2.682) (0.368,2.133) (0.460,1.589) (0.552,1.109) (0.644,0.725) (0.736,0.445) (0.828,0.256) (0.920,0.139) (1.012,0.071) (1.104,0.034) (1.196,0.016) (1.288,0.007) (1.380,0.003) (1.472,0.001) (1.564,0.001) (1.656,0.000) (1.748,0.000) (1.840,0.000) (1.932,0.000) (2.024,0.000) (2.116,0.000) (2.208,0.000) (2.300,0.000) (2.392,0.000) (2.484,0.000) (2.576,0.000) (2.668,0.000) (2.760,0.000) (2.852,0.000) (2.944,0.000) (3.036,0.001) (3.128,0.002) (3.220,0.003) (3.312,0.007) (3.404,0.012) (3.496,0.023) (3.588,0.040) (3.680,0.068) (3.772,0.109) (3.864,0.168) (3.956,0.246) (4.048,0.340) (4.140,0.444) (4.232,0.547) (4.324,0.634) (4.416,0.692) (4.508,0.709) (4.600,0.682) (4.692,0.616) (4.784,0.523) (4.876,0.417) (4.968,0.313) (5.060,0.221) (5.152,0.148) (5.244,0.094) (5.336,0.057) (5.428,0.033) (5.520,0.019) (5.612,0.011) (5.704,0.006) (5.796,0.004) (5.888,0.002) (5.980,0.002) (6.072,0.001) (6.164,0.001) (6.256,0.001) (6.348,0.001) (6.440,0.001) (6.532,0.001) (6.624,0.002) (6.716,0.002) (6.808,0.002) (6.900,0.003) (6.992,0.004) (7.084,0.005) (7.176,0.006) (7.268,0.007) (7.360,0.010) (7.452,0.013) (7.544,0.017) (7.636,0.023) (7.728,0.032) (7.820,0.043) (7.912,0.057) (8.004,0.074) (8.096,0.093) (8.188,0.112) (8.280,0.128) (8.372,0.140) (8.464,0.145) (8.556,0.142) (8.648,0.132) (8.740,0.116) (8.832,0.097) (8.924,0.077) (9.016,0.059) (9.108,0.043) (9.200,0.031) (9.292,0.021) (9.384,0.015) (9.476,0.010) (9.568,0.007) (9.660,0.005) (9.752,0.004) (9.844,0.003) (9.936,0.003) (10.028,0.003) (10.120,0.003) (10.212,0.003) (10.304,0.004) (10.396,0.005) (10.488,0.006) (10.580,0.008) (10.672,0.011) (10.764,0.016) (10.856,0.022) (10.948,0.031) (11.040,0.043)};
\end{tikzpicture}

\smallskip

{\footnotesize The echo for $p=0.338$ (magenta), and the one predicted for $p=0.97$ (blue, dashed), for $J/B>0$.}
\end{center}

The first maximum is at 0.489 ms, in agreement with the measured value, which is $0.480\pm0.010$ ms. For the enriched metal there is one more maximum, at half of this time, as noticed in \cite{fwe}. Indeed, with 12 neighbors, the product of the cosines is almost always positive, when all the cosines are close to $-1$. This could be checked with the samples of \cite{sea}, after adding some gold.

With $B=0$ the echo does not give the sign of $J$, because the cosine is even. With $B\neq0$ it gives something, and we will come back to this in section 8. In theory, the sign can be found from the formula in \cite{rki}, where $J$ is proportional to $x\cos x-\sin x$, with $x=2k_Fd$. With $k_F=1.95$ \AA$^{-1}$, as used in \cite{whr}, we have $x=10.8$, which is not far from a zero of this function, and the electrons of platinum are not free anyway. So, the sign of $J$ must come from experiments. Until section 8 we assume that we have a ferromagnet, and we will see there that for $J>0$ the same results hold at negative temperatures.

\section{The line of the pure metal}

In the pure metal all the spins have the same frequency, and the situation is different. The couplings $JS_xS_y$ commute with the total spin, so they give no beats, and they only make the line narrower, by averaging the other couplings \cite{awi}, \cite{vve}. We are interested in the way this depends on $p$, because here there are 2 measurements, for natural platinum and for the enriched one.

In a strong field the energy is, with $B_{xy}=B(1-3\cos^2\theta_{xy})/2$ for the neighbors, or more generally for any function $B_{xy}$ and for any couplings $J_{xy}$, as follows:
$$H=\sum_{(xy)}J_{xy}S_xS_y+B_{xy}(3S_x^zS_y^z-S_xS_y)$$
The signal at high temperature is $Tr(M(t)M)/Tr(M^2)$, with $M=\sum_xS_x^x$. We denote by $m_2,m_4$ the second and the fourth moments of its Fourier transform, averaged over the places.

\begin{proposition}
The second moment is proportional to $p$, being given by
$$m_2=\frac{9p}{4}\sum_{y\neq x}B_{xy}^2$$
and the part of the fourth moment which is quadratic in $J$ is proportional to $p^2$, being given by
$$m_4^{JJ}=\frac{9p^2}{8}\sum_{y,z}J_{xy}^2(B_{xz}-B_{yz})^2+J_{xy}J_{xz}(B_{xz}-B_{yz})(B_{xy}-B_{zy})$$
with the sum being over the atoms $y,z$ which are different, and different from $x$.
\end{proposition}

\begin{proof}
We have $m_2=-Tr([H,M]^2)/Tr(M^2)$ and $m_4=Tr([H,[H,M]]^2)/Tr(M^2)$, as in \cite{vve}. Since $[S_xS_y,M]=0$, only the terms $3B_{xy}S_x^zS_y^z$ contribute to $[H,M]$, which is a sum over the pairs, and we obtain the formula of $m_2$. Regarding $m_4$, the part which is quadratic in $J$ comes from the commutators
$$[J_{xy}S_xS_y,\,[3B_{uv}S_u^zS_v^z,M]]$$
The operator $[S_u^zS_v^z,M]$ does not change when exchanging $u,v$, and $S_uS_v$ is up to constants this exchange, so the above commutator vanishes when the 2 pairs are the same. It vanishes too when they are disjoint. Thus, we have 3 different atoms $x,y,z$, which are all occupied with probability $p^3$. By grouping the terms having the same 3 atoms, and by computing the traces, we obtain the formula in the statement, after dividing by the concentration $p$ of the spins.
\end{proof}

The program {\tt moments.py} checks these formulas, for 5 spins with random couplings. For the crystal of platinum, and for a powder, we can be fully precise:

\begin{proposition}
With equal couplings $J,B$ between the $12$ neighbors, and with the average over the directions of the field, we have
$$m_2=\frac{27}{5}\,pB^2\quad,\quad m_4=\frac{729}{10}\,p^2J^2B^2+\frac{729}{140}\,p(1+11p)B^4$$
and so with $|J|=4.0$ and $B=0.655$ kHz, the part with $J^2$ is more than $97\%$ of $m_4$, for $p\geq0.338$.
\end{proposition}

\begin{proof}
The average of $(1-3\cos^2\theta)^2$ is $4/5$, so the average of $B_{xy}^2$ is $B^2/5$, and with 12 neighbors we obtain $m_2$. As for $m_4$, the operator $[H,[H,M]]$ is a sum of terms containing one or 3 atoms, so the trace of its square is a sum over the connected sets with 2 or 3 atoms. For each atom there are 6 bonds, then $24,12,6$ pairs of bonds with angles $120^\circ,90^\circ,180^\circ$, and 8 triangles. The corresponding traces are polynomials in the coordinates of the direction of the field, which can be averaged exactly, and by adding them we obtain the formula.
\end{proof}

The program {\tt line.py} checks this, by enumerating the sets with 2 and 3 atoms. According to the theory of Anderson and Weiss \cite{awi}, the decay rate $1/T_2$ of the signal is then proportional to $m_2^{3/2}/m_4^{1/2}$, and we are led to the following conclusion:

\begin{theorem}
In the approximation of Anderson and Weiss, for $|J|\gg B$, and for $p$ which is not too small, the decay rate $1/T_2$ of the signal is proportional to $\sqrt p$. Between natural platinum and the metal with $97\%$ of the isotope $195$ it is thus multiplied by $\sqrt{0.97/0.338}=1.69$.
\end{theorem}

\begin{proof}
By the above we have $m_2=ap$ and $m_4\simeq bp^2$, with $a,b$ not depending on $p$, and so $m_2^{3/2}/m_4^{1/2}\simeq a^{3/2}b^{-1/2}p^{1/2}$.
\end{proof}

With the formula used in \cite{afr}, namely $1/T_2=2\pi\cdot2.36\,(B^2/|J|)\sqrt p$, and with the above values of $J,B$, we obtain $T_2=1.08$ ms and $T_2=0.64$ ms. The first value is not a prediction, because $B$ was found in this way, from the value $T_2=1.1$ ms in \cite{wal}. As for the second one, Suzuki et al.\ found in \cite{sea} that $1/T_2$ depends on the field, and by extrapolating to zero field they obtained 0.833 ms and 0.435 ms, for the 2 metals. The quotient is 1.91, which is not far from 1.69. The dependence on the field was not explained, and the iron, that we will discuss later, can play a role there.

\section{Entropy of random spins}

We assume from now on that $J<0$, and we keep only the main part of the energy. So, we have
$$H=J\sum_{(xy)}S_xS_y$$
with the sum being over the pairs of neighbors which are both occupied. We consider cubic boxes, with periodic conditions, and we denote by $F,E,S$ the free energy, the energy and the entropy per spin, averaged over the places, in the limit of big boxes. This limit exists, and $F(p,T)$ is concave in $T$, and continuous in $p$, because changing the state of one atom changes $\ln Z$ by a bounded quantity. We have $S=-\partial F/\partial T$, except perhaps for countably many temperatures, and $S$ is increasing in $T$.

At high temperature there is a formula for any $p$, coming from the one in \cite{lcd}:

\begin{proposition}
With $12$ equal couplings, the entropy per spin satisfies
$$S=\ln2-\frac{9pJ^2}{16T^2}+\frac{(12p^2-3p)J^3}{16T^3}+O\left(\frac{1}{T^4}\right)$$
with the units being such that $k_B=1$.
\end{proposition}

\begin{proof}
In \cite{lcd} we have $pS=p\ln2-\kappa_2/2T^2+\kappa_3/3T^3+\ldots$, with the following numbers, when $J_1,J_2$ are the couplings with the 6 neighbors in a plane, and with the 6 other ones:
$$\kappa_2=\frac{9p^2}{16}(J_1^2+J_2^2)\quad,\quad\kappa_3=-\frac{9p^2}{32}(J_1^3+J_2^3)+\frac{9p^3}{16}(J_1^3+3J_1J_2^2)$$
These formulas were proved for planes of type $ABAB\ldots$, and the numbers of bonds and of triangles being the same for planes of type $ABCABC\ldots$, they hold here too. With $J_1=J_2=J$ we obtain $\kappa_2=9p^2J^2/8$ and $\kappa_3=-9p^2J^3/16+9p^3J^3/4$, and this gives the result.
\end{proof}

At low temperature what matters are the clusters. When all the clusters are finite, the formula below was found in \cite{lcd}. Here we prove it in general, including the infinite cluster:

\begin{theorem}
For any $p\in(0,1]$ and $T>0$ we have, with $C$ being a universal constant,
$$0\leq S(p,T)-s(p)\leq C\sqrt{\frac{T}{|J|}}\quad,\quad s(p)=\left<\frac{\ln(n+1)}{n}\right>$$
with $n$ being the size of the cluster of a random spin, and with the fraction being $0$ when $n=\infty$. In particular we have $S(p,T)\to s(p)$ when $T\to0$.
\end{theorem}

\begin{proof}
We will prove this for any finite graph, with $N$ spins, and with the energy $J\sum S_xS_y$ over the edges. Let $S_G$ be its entropy, and $D=\prod_C(n_C+1)$, with the product being over the connected components. Our claim is that we have
$$0\leq S_G-\ln D\leq CN\sqrt{T/|J|}$$
This gives the result, by averaging over the places. Indeed, $(\ln D)/N$ is the average of $\ln(n+1)/n$ over the spins, and when the box grows this goes to $s(p)$, because the clusters with $n<k$ are seen locally, and the other ones contribute at most $\ln(k+1)/k$.

(1) With $P_{xy}$ being the exchange of 2 spins, $q_{xy}=(1-P_{xy})/2$ is a projection, and the energy is $H=E_0+|J|\sum q_{xy}$. The states of minimal energy are those which do not change when permuting the spins inside the components, and they form a space of dimension $D$. So $S_G\geq\ln D$.

(2) In each component, having $n$ spins, we walk along a tree containing all the spins, by passing 2 times by each edge. We visit in this way $2n-1$ places, and we mark the first visit of each spin. We complete the length to a power of 2, which is less than $4n$, and then we cut the walk into 2 halves, each half into 2 halves, and so on. We obtain at most $4N/M$ intervals of length $M$, for any $M=1,2,4,\ldots$ For an interval $A$, with $m$ marked spins, let $j_A$ be the total spin of these spins, and set
$$r_A=\frac m2-j_A\quad,\quad k_A=j_{A'}+j_{A''}-j_A$$
with $A',A''$ being the halves of $A$. These are integers $\geq0$, and since $r_A=r_{A'}+r_{A''}+k_A$, we have $k_A\leq r_A$. The numbers $j_A$ can be measured at the same time, and they are determined by the numbers $k_A$. When they are known, what remains are the directions of the total spins of the components, with at most $D$ possibilities. Since a measurement can only increase the entropy, we obtain
$$S_G\leq\ln D+\sum_Ag(\left<k_A\right>)\quad,\quad g(u)=(1+u)\ln(1+u)-u\ln u$$
because $g(u)$ is the maximal entropy of a random integer $\geq0$ with average $u$.

(3) Let $x,y$ be marked spins in $A$. The path between them, along the tree, is inside the walk of $A$, so $P_{xy}$ is a product of at most $2M$ exchanges of neighbors, with each edge of the path being used at most 2 times. Since $||(1-P)\psi||^2=4\left<\psi,q\psi\right>$, by using the triangle inequality and then the Cauchy-Schwarz inequality we obtain $q_{xy}\leq4M\sum_{e\in A}q_e$. On the other hand, by computing the square of the total spin we have
$$\sum_{x<y\in A}q_{xy}=\frac{r_A(m+1-r_A)}{2}\geq\frac{mr_A}{4}$$
because $r_A\leq m/2$. We conclude that $r_A\leq8M^2\sum_{e\in A}q_e$. Since each edge belongs to at most 2 intervals of length $M$, with $\delta=\left<H-E_0\right>/(N|J|)$ we obtain $\sum_A\left<k_A\right>\leq16M^2N\delta$, with the sum being over the intervals of length $M$. For more on inequalities of this type, see \cite{rri}.

(4) Since $g$ is concave, and $a\,g(b/a)$ increases with $a$, we obtain from (2,3) that
$$S_G-\ln D\leq N\sum_{M=2,4,8,\ldots}\frac4M\,g(4M^3\delta)\leq C_1N\delta^{1/3}$$
with the last estimate coming by looking separately at $M^3<1/4\delta$ and $M^3>1/4\delta$, where $g(u)$ is at most of order $u(1+|\ln u|)$, respectively $1+\ln u$. Finally, the free energy is at most $E_0-T\ln D$, so $N|J|\delta\leq T(S_G-\ln D)$. Thus $X=(S_G-\ln D)/N$ satisfies $X\leq C_1(XT/|J|)^{1/3}$, and so $X\leq C_1^{3/2}\sqrt{T/|J|}$, as claimed.
\end{proof}

The program {\tt uniform.py} computes the constants in this proof, $C_1=50$ and $C=C_1^{3/2}=352$, and tests the inequality for 60 small graphs, where $C=0.44$ is enough. For the class of all graphs the exponent $1/2$ cannot be improved. Indeed, for a path with $n$ spins there are $n-1$ states with energy $|J|(1-\cos(\pi/n))$ above the minimal one, and when $T$ equals this energy, which is of order $1/n^2$, we have
$$S_G-\ln(n+1)\geq\ln\left(1+\frac{n-1}{e(n+1)}\right)$$
so the entropy per spin is above its limit by at least a constant times $1/n$, which is of order $\sqrt T$. For a full crystal the decrease must be faster, of order $T^{3/2}$, as predicted by the theory of magnons.

In short, the infinite cluster has no entropy left at $T=0$, and the finite ones have a bit, due to the directions of their total spins. See \cite{sbb} for the entropy of such spins in simpler approximations. Here are the values of $s(p)$, as part of the maximal value $\ln2$, obtained with the program {\tt clusters.py}, with boxes of $110^3$ atoms:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$p$&0.1&0.15&0.1992&0.221&0.25&0.3&0.338\\
\hline
$s(p)/\ln2$&0.693&0.482&0.231&0.140&0.072&0.024&0.010\\
\hline
\end{tabular}
\end{center}

Thus for natural platinum only 1\% of the entropy is left. At the threshold the value is 23\%. The value 0.221 is the concentration of the isotope 207 in natural lead, whose crystal is the same.

Let us see now how the entropy decreases with the temperature. This can be computed by integrating the energy, which is given by the simulations explained in the next section:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(9.90,0) node[right] {\small $T$ ($\mu$K)};\draw[->] (0,0)--(0,4.15) node[above] {\small $S/\ln2$};
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0};\draw (1.900,0)--(1.900,-.08) node[below] {\footnotesize 0.2};\draw (3.800,0)--(3.800,-.08) node[below] {\footnotesize 0.4};\draw (5.700,0)--(5.700,-.08) node[below] {\footnotesize 0.6};\draw (7.600,0)--(7.600,-.08) node[below] {\footnotesize 0.8};\draw (9.500,0)--(9.500,-.08) node[below] {\footnotesize 1};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0};\draw (0,1.900)--(-.08,1.900) node[left] {\footnotesize 0.5};\draw (0,3.800)--(-.08,3.800) node[left] {\footnotesize 1};
\draw[blue,thick,dashed] plot coordinates {(2.933,1.330) (2.971,1.386) (3.010,1.432) (3.049,1.475) (3.088,1.523) (3.127,1.563) (3.166,1.602) (3.205,1.653) (3.243,1.714) (3.282,1.776) (3.321,1.824) (3.360,1.872) (3.399,1.934) (3.438,1.999) (3.477,2.059) (3.515,2.117) (3.554,2.177) (3.593,2.239) (3.632,2.303) (3.671,2.365) (3.710,2.423) (3.749,2.478) (3.787,2.529) (3.826,2.577) (3.865,2.622) (3.904,2.665) (3.943,2.704) (3.982,2.741) (4.021,2.776) (4.059,2.808) (4.098,2.838) (4.137,2.867) (4.176,2.893) (4.215,2.918) (4.254,2.941) (4.293,2.963) (4.332,2.984) (4.370,3.003) (4.409,3.022) (4.448,3.039) (4.487,3.056) (4.526,3.072) (4.565,3.087) (4.604,3.101) (4.642,3.115) (4.681,3.128) (4.720,3.141) (4.759,3.153) (4.798,3.166) (4.837,3.177) (4.876,3.189) (4.914,3.200) (4.953,3.211) (4.992,3.221) (5.031,3.232) (5.070,3.242) (5.109,3.252) (5.148,3.261) (5.186,3.271) (5.225,3.280) (5.264,3.289) (5.303,3.298) (5.342,3.306) (5.381,3.315) (5.420,3.323) (5.458,3.331) (5.497,3.338) (5.536,3.346) (5.575,3.353) (5.614,3.361) (5.653,3.368) (5.692,3.374) (5.731,3.381) (5.769,3.388) (5.808,3.394) (5.847,3.400) (5.886,3.406) (5.925,3.412) (5.964,3.418) (6.003,3.424) (6.041,3.429) (6.080,3.434) (6.119,3.440) (6.158,3.445) (6.197,3.450) (6.236,3.455) (6.275,3.460) (6.313,3.464) (6.352,3.469) (6.391,3.473) (6.430,3.478) (6.469,3.482) (6.508,3.486) (6.547,3.490) (6.585,3.494) (6.624,3.498) (6.663,3.502) (6.702,3.506) (6.741,3.510) (6.780,3.513) (6.819,3.517) (6.857,3.521) (6.896,3.524) (6.935,3.527) (6.974,3.531) (7.013,3.534) (7.052,3.537) (7.091,3.540) (7.129,3.543) (7.168,3.546) (7.207,3.549) (7.246,3.552) (7.285,3.555) (7.324,3.558) (7.363,3.561) (7.402,3.563) (7.440,3.566) (7.479,3.569) (7.518,3.571) (7.557,3.574) (7.596,3.576) (7.635,3.579) (7.674,3.581) (7.712,3.584) (7.751,3.586) (7.790,3.588) (7.829,3.591) (7.868,3.593) (7.907,3.595) (7.946,3.597) (7.984,3.599) (8.023,3.601) (8.062,3.604) (8.101,3.606) (8.140,3.608) (8.179,3.609) (8.218,3.611) (8.256,3.613) (8.295,3.615) (8.334,3.617) (8.373,3.619) (8.412,3.621) (8.451,3.622) (8.490,3.624) (8.528,3.626) (8.567,3.628) (8.606,3.629) (8.645,3.631) (8.684,3.633) (8.723,3.634) (8.762,3.636) (8.801,3.637) (8.839,3.639) (8.878,3.640) (8.917,3.642) (8.956,3.643) (8.995,3.645) (9.034,3.646) (9.073,3.648) (9.111,3.649) (9.150,3.650) (9.189,3.652) (9.228,3.653) (9.267,3.654) (9.306,3.656) (9.345,3.657) (9.383,3.658) (9.422,3.659) (9.461,3.661) (9.500,3.662)};
\draw[magenta,very thick] plot coordinates {(0.350,1.011) (0.404,1.163) (0.458,1.312) (0.513,1.457) (0.567,1.594) (0.621,1.710) (0.675,1.815) (0.729,1.910) (0.783,1.997) (0.837,2.079) (0.892,2.159) (0.946,2.235) (1.000,2.306) (1.054,2.372) (1.108,2.435) (1.162,2.494) (1.216,2.550) (1.271,2.604) (1.325,2.656) (1.379,2.705) (1.433,2.752) (1.487,2.796) (1.541,2.839) (1.595,2.879) (1.650,2.917) (1.704,2.954) (1.758,2.988) (1.812,3.021) (1.866,3.052) (1.920,3.082) (1.974,3.110) (2.029,3.137) (2.083,3.162) (2.137,3.186) (2.191,3.209) (2.245,3.231) (2.299,3.251) (2.353,3.271) (2.408,3.290) (2.462,3.308) (2.516,3.325) (2.570,3.341) (2.624,3.357) (2.678,3.371) (2.732,3.385) (2.787,3.399) (2.841,3.412) (2.895,3.424) (2.949,3.436) (3.003,3.447) (3.057,3.458) (3.111,3.468) (3.165,3.478) (3.220,3.488) (3.274,3.497) (3.328,3.505) (3.382,3.514) (3.436,3.522) (3.490,3.529) (3.544,3.537) (3.599,3.544) (3.653,3.551) (3.707,3.558) (3.761,3.564) (3.815,3.570) (3.869,3.576) (3.923,3.582) (3.978,3.587) (4.032,3.592) (4.086,3.598) (4.140,3.603) (4.194,3.607) (4.248,3.612) (4.302,3.616) (4.357,3.621) (4.411,3.625) (4.465,3.629) (4.519,3.633) (4.573,3.636) (4.627,3.640) (4.681,3.644) (4.736,3.647) (4.790,3.650) (4.844,3.653) (4.898,3.657) (4.952,3.660) (5.006,3.662) (5.060,3.665) (5.115,3.668) (5.169,3.671) (5.223,3.673) (5.277,3.676) (5.331,3.678) (5.385,3.681) (5.439,3.683) (5.494,3.685) (5.548,3.687) (5.602,3.689) (5.656,3.691) (5.710,3.693) (5.764,3.695) (5.818,3.697) (5.873,3.699) (5.927,3.701) (5.981,3.703) (6.035,3.704) (6.089,3.706) (6.143,3.708) (6.197,3.709) (6.252,3.711) (6.306,3.712) (6.360,3.714) (6.414,3.715) (6.468,3.717) (6.522,3.718) (6.576,3.719) (6.631,3.721) (6.685,3.722) (6.739,3.723) (6.793,3.724) (6.847,3.725) (6.901,3.727) (6.955,3.728) (7.010,3.729) (7.064,3.730) (7.118,3.731) (7.172,3.732) (7.226,3.733) (7.280,3.734) (7.334,3.735) (7.388,3.736) (7.443,3.737) (7.497,3.738) (7.551,3.739) (7.605,3.739) (7.659,3.740) (7.713,3.741) (7.767,3.742) (7.822,3.743) (7.876,3.743) (7.930,3.744) (7.984,3.745) (8.038,3.746) (8.092,3.746) (8.146,3.747) (8.201,3.748) (8.255,3.749) (8.309,3.749) (8.363,3.750) (8.417,3.750) (8.471,3.751) (8.525,3.752) (8.580,3.752) (8.634,3.753) (8.688,3.754) (8.742,3.754) (8.796,3.755) (8.850,3.755) (8.904,3.756) (8.959,3.756) (9.013,3.757) (9.067,3.757) (9.121,3.758) (9.175,3.758) (9.229,3.759) (9.283,3.759) (9.338,3.760) (9.392,3.760) (9.446,3.761) (9.500,3.761)};
\fill[magenta] (0.443,1.269) circle (.09);\fill[blue] (3.643,2.321) circle (.09);
\end{tikzpicture}

\smallskip

{\footnotesize Entropy per spin, divided by $\ln2$, for $p=0.338$ (magenta) and for $p=1$ (blue, dashed), with the ordering temperatures marked by points.}
\end{center}

We can see that the 2 curves are very different. For the pure isotope most of the entropy disappears close to the ordering temperature. For natural platinum the decrease is slow, because the spins having many neighbors become parallel well before those having only one or 2.

\section{Order and its temperatures}

When simulating a ferromagnet with spins $1/2$ one can use random permutations, as explained in \cite{tcs}, \cite{tot}. The energy of a bond is up to a constant $JP_{xy}/2$, with $P_{xy}$ being the exchange of the 2 spins, so by expanding $e^{-H/T}$ we obtain exchanges at random times, with rate $|J|/2$ for each bond, during a time $1/T$. Each configuration has weight $2^c$, with $c$ being the number of cycles of the resulting permutation, and there is no sign problem. The program {\tt exchange.c} does this, for any $p$, by alternating the choice of the exchanges and the choice of the signs of the cycles \cite{eve}. The program {\tt check\_exchange.py} compares the results with exact computations, for the 8 atoms of the smallest box, averaged over all the $2^8$ choices of places.

We say that there is order when the magnetization $m(h)$ in a field $h$ does not go to $0$ with $h$, and we denote by $T_c(p)$ the supremum of the temperatures where this happens, with $T_c(p)=0$ when there is no such temperature. For $p=1$ proofs of the existence of the order were announced recently, in \cite{oai} for the cubic crystal, and in \cite{oab} for more general crystals and couplings, and for $p_c<p<1$ this is an open problem, as explained in \cite{lcd}. In the other direction, we have:

\begin{theorem}
There is no order at $T>0$ when $p\,v(T)<p_c$, with
$$v(T)=1-\left(1-\sqrt{1-e^{-|J|/T}}\right)^{12}$$
and so we have $T_c(p)\to0$ when $p\to p_c$, and $T_c(p)=0$ for $p\leq p_c$.
\end{theorem}

\begin{proof}
In a field $h$ the configurations of exchanges explained above have as weight the product over the cycles of $2\cosh(nh/2T)$, with $n$ being the length of the cycle. An exchange either cuts a cycle, or joins 2 cycles, and in both cases this weight is multiplied by at most 2. So, when the exchanges on the other bonds are known, the weight of having $k$ exchanges on a given bond, compared to the one of having none, is at most $(|J|/T)^k/k!$, and the probability of having at least one is at most $u=1-e^{-|J|/T}$, as in \cite{lcd}. Thus, the bonds which are used are contained in a percolation where the bonds between occupied atoms are open independently, with probability $u$. If $n$ is the size of the cluster of an occupied atom, in this percolation, the average of its spin in the direction of $h$ is at most the average of $\tanh(nh/2T)/2$, and this goes to 0 with $h$, when the clusters are finite.

Now let us cut each bond into 2 halves, which are open independently, with probability $\sqrt u$, and say that the bond is open when both halves are open. An occupied atom belonging to an open bond must have at least one open half, among its 12 halves, and this happens with probability $v(T)$, independently for the different atoms. So, the clusters with at least 2 spins are contained in those of a percolation with concentration $p\,v(T)$. When this is smaller than $p_c$ the clusters are finite, and there is no order. Since $v(T)<1$ for any $T>0$, this holds for any $p\leq p_c$, and for $p>p_c$ close enough to $p_c$, depending on $T$.
\end{proof}

By combining this with the results in section 3, we can prove the second part of Theorem A:

\begin{theorem}
When $p>p_c$ goes to $p_c$, the entropy $S(p,T_c(p))$, with the convention $S(p,0)=s(p)$, goes to $s(p_c)$. More precisely, with $d=1-p_c/p$ we have
$$\frac{T_c(p)}{|J|}\leq\frac{12}{\ln(1/d)-12\ln2}\quad,\quad |S(p,T_c(p))-s(p_c)|\leq\frac{C'}{\sqrt{\ln(1/d)}}$$
for $d$ small enough, with $C'$ being a constant.
\end{theorem}

\begin{proof}
If there is order at $T$, then $p\,v(T)\geq p_c$ by Theorem 4.1, and by using $1-\sqrt{1-y}\geq y/2$ we obtain
$$d\geq\left(1-\sqrt{1-e^{-|J|/T}}\right)^{12}\geq2^{-12}e^{-12|J|/T}$$
which gives the first inequality. By Theorem 3.2 the entropy at $T_c(p)$ differs from $s(p)$ by at most $C\sqrt{T_c(p)/|J|}$, so it remains to compare $s(p)$ with $s(p_c)$. We can go from $p_c$ to $p$ by adding spins at the empty atoms, independently, with probability $a=(p-p_c)/(1-p_c)$. A cluster with $n$ spins has at most $12n$ empty neighbors, so it changes with probability at most $12na$, and then it grows. Since $\ln(n+1)/n$ decreases with $n$, we obtain
$$0\leq s(p_c)-s(p)\leq\left<\frac{\ln(n+1)}{n}\,\min(1,12na)\right>\leq12a\ln\left(1+\frac{1}{12a}\right)$$
and since $a$ is of order $d$, this is much smaller than the other error.
\end{proof}

These are only upper bounds, and we expect that $T_c(p)$ goes faster to 0. Let us find now the ordering temperatures. At the transition, for $p=1$, the average of the square of the magnetization decreases with the size $L$ of the box as $L^{-1.036}$, with the exponent being the one of the classical ferromagnet in dimension 3, and for a random crystal the exponent should be the same, for $L$ big. So for each $p$ we look for the point where the curves for 2 sizes $L$, multiplied by $L^{1.036}$, cross, by using the temperatures close to this point. We do this for $L=8,16$, and then for $L=12,24$, with between 24 and 400 random choices of the places. The program {\tt runs.py} makes the simulations, and {\tt analysis.py} finds the results, with $T_c$ in units of $|J|$, for the 2 choices of sizes, and then, for the bigger sizes, with $T_c$ in microkelvins, with $|J|=4.0$ kHz, and with the part of the entropy which must be removed:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
$p$&0.25&0.3&0.338&0.4&0.5&0.6&0.8&0.97&1\\
\hline
$T_c/|J|$ ($8,16$)&0.081&0.172&0.250&0.390&0.640&0.913&1.462&1.931&2.010\\
\hline
$T_c/|J|$ ($12,24$)&0.076&0.166&0.243&0.385&0.637&0.905&1.447&1.918&1.998\\
\hline
$T_c$ ($\mu$K)&0.015&0.032&0.047&0.074&0.122&0.174&0.278&0.368&0.384\\
\hline
entropy&71\%&68\%&67\%&64\%&57\%&52\%&45\%&40\%&39\%\\
\hline
\end{tabular}
\end{center}

The statistical errors of $T_c/|J|$, found by resampling the choices of the places, are between 0.001 and 0.005. What matters more is the dependence on the sizes. Between the 2 lines the change is less than 2\% for $p\geq0.4$, then 3\% for natural platinum, and 7\% for $p=0.25$, always in the same direction, so the limits can be a bit smaller. The entropy changes by about 1\% of $\ln2$. There is also the error of 5\% for $J$. For $p=1$ the value known from series is $T_c=2.01|J|$ \cite{gbp}, and the entropy to be removed is 36\% in \cite{gbp}, and 38\% in \cite{dmi}, compared to our 39\%. So, our values of the entropy can be too big by 2 or 3\%, and this does not change the conclusions. Here is the picture:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(5.50,0) node[right] {\small $p$};\draw[->] (0,0)--(0,3.70) node[above] {\small $T_c/|J|$};
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0};\draw (1.036,0)--(1.036,-.08) node[below] {\footnotesize $p_c$};\draw (2.600,0)--(2.600,-.08) node[below] {\footnotesize 0.5};\draw (5.200,0)--(5.200,-.08) node[below] {\footnotesize 1};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0};\draw (0,1.545)--(-.08,1.545) node[left] {\footnotesize 1};\draw (0,3.091)--(-.08,3.091) node[left] {\footnotesize 2};
\draw[magenta,very thick] plot coordinates {(1.036,0.000) (1.300,0.117) (1.560,0.257) (1.758,0.376) (2.080,0.595) (2.600,0.985) (3.120,1.398) (4.160,2.237) (5.044,2.964) (5.200,3.087)};
\fill[magenta] (1.300,0.117) circle (.07);\fill[magenta] (1.560,0.257) circle (.07);\fill[magenta] (1.758,0.376) circle (.07);\fill[magenta] (2.080,0.595) circle (.07);\fill[magenta] (2.600,0.985) circle (.07);\fill[magenta] (3.120,1.398) circle (.07);\fill[magenta] (4.160,2.237) circle (.07);\fill[magenta] (5.044,2.964) circle (.07);\fill[magenta] (5.200,3.087) circle (.07);
\begin{scope}[xshift=7.4cm]
\draw[->] (0,0)--(5.50,0) node[right] {\small $p$};\draw[->] (0,0)--(0,3.70) node[above] {\small entropy};
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0};\draw (1.036,0)--(1.036,-.08) node[below] {\footnotesize $p_c$};\draw (2.600,0)--(2.600,-.08) node[below] {\footnotesize 0.5};\draw (5.200,0)--(5.200,-.08) node[below] {\footnotesize 1};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0\%};\draw (0,0.850)--(-.08,0.850) node[left] {\footnotesize 20\%};\draw (0,1.700)--(-.08,1.700) node[left] {\footnotesize 40\%};\draw (0,2.550)--(-.08,2.550) node[left] {\footnotesize 60\%};\draw (0,3.400)--(-.08,3.400) node[left] {\footnotesize 80\%};
\draw[magenta,very thick] plot coordinates {(1.300,3.034) (1.560,2.901) (1.758,2.830) (2.080,2.708) (2.600,2.430) (3.120,2.229) (4.160,1.927) (5.044,1.684) (5.200,1.654)};
\draw[blue,thick,dashed] (1.036,3.268)--(1.300,3.034);
\fill[magenta] (1.300,3.034) circle (.07);\fill[magenta] (1.560,2.901) circle (.07);\fill[magenta] (1.758,2.830) circle (.07);\fill[magenta] (2.080,2.708) circle (.07);\fill[magenta] (2.600,2.430) circle (.07);\fill[magenta] (3.120,2.229) circle (.07);\fill[magenta] (4.160,1.927) circle (.07);\fill[magenta] (5.044,1.684) circle (.07);\fill[magenta] (5.200,1.654) circle (.07);\fill[blue] (1.036,3.268) circle (.08);
\end{scope}
\end{tikzpicture}

\smallskip

{\footnotesize Left: ordering temperature, in units of $|J|$. Right: part of the entropy to be removed for having the order, with the limit at the threshold, coming from Theorem 4.2, being in blue.}
\end{center}

The left curve is almost a line, from $p=1$ until about $p=0.4$, and then it bends and goes to 0. In \cite{whr} it was supposed that the ordering temperature is proportional to the number of neighbors, and this would give $0.338\times2.01=0.68$ instead of 0.24, which is almost 3 times too much. The right curve explains what happens with the cooling, and this will be our next topic.

\section{Cooling the natural metal}

The nuclei are cooled in 2 steps. First, in a strong field $b$, and at a temperature $T_i$ given by the electrons, the spins become partly parallel, and the part of the entropy which is removed is
$$r=1-\frac{\ln(2\cosh x)-x\tanh x}{\ln2}\quad,\quad x=\frac{\mu b}{k_BT_i}$$
with $\mu$ being the magnetic moment of the nucleus, so that $x=0.218\,b/T_i$, with $b$ in tesla and $T_i$ in millikelvins. Then the field is decreased, and if this is done slowly, but faster than the contact with the electrons, the entropy of the spins does not change. So, the order appears when $r$ is at least the number in the above table.

There is a hidden assumption here, namely that the spins remain in equilibrium with each other. The energy $J\sum S_xS_y$ commutes with the total spin, so with this energy only, and with a field which keeps its direction, the initial state would not change at all. What transfers the energy between the field and the couplings is the part measured by $B$, and this is efficient when the field is comparable with the couplings, which are of 0.44 mT. There the decrease must be slow compared to the time of this transfer, which is not shorter than $T_2\simeq1$ ms, and fast compared to the contact with the electrons. In silver this works, with some losses \cite{olo}. So, the numbers below are for ideal conditions.

In \cite{whr} the field was 0.37 T, with $T_i=0.1$ mK, and this gives $r=0.35$, in agreement with the value 36\% given there. This is less than what we need, even for the pure isotope, but not by much. For natural platinum, we have:

\begin{proposition}
With the values in the above table, at $T_i=0.1$ mK the field which is needed for having the order is $0.62$ T for natural platinum, and $0.40$ T for the metal with $97\%$ of the isotope $195$. With the field of $0.37$ T, natural platinum would reach only $0.12$ $\mu$K in zero field, in ideal conditions, and this is $2.6$ times the ordering temperature.
\end{proposition}

\begin{proof}
The function $r(x)$ is increasing, and by solving $r(x)=r$ for the 2 values in the table, we obtain the fields. As for the last assertion, this comes by looking at the curve of the entropy, in section 3, at the point where the part which is removed is 0.35.
\end{proof}

There is one more thing to be taken into account, namely the contact with the electrons. The relaxation time of the nuclei is $\tau=\kappa/T_e$, with $T_e$ being the temperature of the electrons, and with $\kappa=30$ mK$\,$s for pure platinum in a strong field. In a small field this is half of it, and with iron it is even smaller, about 5 mK$\,$s in \cite{whr}. So at $T_e=0.1$ mK we have a few minutes at best, and less than one minute with iron. In the same paper the electrons were cooled too, down to 1.5 $\mu$K, and there $\tau$ is about one hour, even with iron. So, the time is not a problem, when the electrons are cooled by the nuclei of the same metal.

In practice the minimal temperature of the nuclei was 0.3 $\mu$K, instead of the above 0.12 $\mu$K. This means that in zero field something else was acting on the nuclei, and our next purpose is to understand this.

\section{Fields of the iron atoms}

The natural suspect is the iron. An atom of iron in platinum polarizes the electrons around it, and has a total moment of about 8 Bohr magnetons. In \cite{whr} the samples had 11 and 41 parts per million of iron, and these moments were seen to freeze in random directions, as in a spin glass, at 2.7 and 8.5 mK. At microkelvins they do not move, and for the nuclei they are just sources of a field which is random, and does not change with time.

So, let us put our spins in a random field. The energy is now
$$H=J\sum_{(xy)}S_xS_y-\sum_xS_x(he+g_x)$$
with the sums being over the occupied atoms, with $e$ being a unit vector, and with $g_x\in\mathbb R^3$ being random, with average 0, and independent of the places. We use boxes of $N^3$ atoms, with periodic conditions, and we denote by $m(h)$ the average over the thermal state, the places and the fields, of the component of $S_x$ along $e$, with $S_x=0$ when $x$ is not occupied. This does not depend on $x$.

The idea of Imry and Ma \cite{ima} is as follows. In a region of size $l$, the sum of the random fields is of order $l^{3/2}$, and by following it the spins win an energy of this order. On the other hand, when turning slowly the spins outside of the region, over a distance $l$, each bond loses an energy of order $1/l^2$, so the total loss is of order $l$. For big $l$ the win is bigger, and so the spins follow the random field, and the order is destroyed:

\begin{center}
\begin{tikzpicture}
\draw[brown,thick,->] (-6.20,-1.40)--(-6.20,-0.92);\draw[brown,thick,->] (-6.20,-0.82)--(-6.20,-0.34);\draw[brown,thick,->] (-6.20,-0.24)--(-6.20,0.24);\draw[brown,thick,->] (-6.20,0.34)--(-6.20,0.82);\draw[brown,thick,->] (-6.20,0.92)--(-6.20,1.40);
\draw[brown,thick,->] (-5.58,-1.40)--(-5.58,-0.92);\draw[brown,thick,->] (-5.58,-0.82)--(-5.58,-0.34);\draw[brown,thick,->] (-5.58,-0.24)--(-5.58,0.24);\draw[brown,thick,->] (-5.58,0.34)--(-5.58,0.82);\draw[brown,thick,->] (-5.58,0.92)--(-5.58,1.40);
\draw[blue,thick,->] (-4.84,-1.37)--(-5.08,-0.95);\draw[blue,thick,->] (-4.84,-0.79)--(-5.08,-0.37);\draw[blue,thick,->] (-4.84,-0.21)--(-5.08,0.21);\draw[blue,thick,->] (-4.84,0.37)--(-5.08,0.79);\draw[blue,thick,->] (-4.84,0.95)--(-5.08,1.37);
\draw[blue,thick,->] (-4.13,-1.28)--(-4.55,-1.04);\draw[blue,thick,->] (-4.13,-0.70)--(-4.55,-0.46);\draw[blue,thick,->] (-4.13,-0.12)--(-4.55,0.12);\draw[blue,thick,->] (-4.13,0.46)--(-4.55,0.70);\draw[blue,thick,->] (-4.13,1.04)--(-4.55,1.28);
\draw[blue,thick,->] (-3.48,-1.16)--(-3.96,-1.16);\draw[blue,thick,->] (-3.48,-0.58)--(-3.96,-0.58);\draw[blue,thick,->] (-3.48,-0.00)--(-3.96,0.00);\draw[blue,thick,->] (-3.48,0.58)--(-3.96,0.58);\draw[blue,thick,->] (-3.48,1.16)--(-3.96,1.16);
\draw[blue,thick,->] (-2.89,-1.04)--(-3.31,-1.28);\draw[blue,thick,->] (-2.89,-0.46)--(-3.31,-0.70);\draw[blue,thick,->] (-2.89,0.12)--(-3.31,-0.12);\draw[blue,thick,->] (-2.89,0.70)--(-3.31,0.46);\draw[blue,thick,->] (-2.89,1.28)--(-3.31,1.04);
\draw[blue,thick,->] (-2.36,-0.95)--(-2.60,-1.37);\draw[blue,thick,->] (-2.36,-0.37)--(-2.60,-0.79);\draw[blue,thick,->] (-2.36,0.21)--(-2.60,-0.21);\draw[blue,thick,->] (-2.36,0.79)--(-2.60,0.37);\draw[blue,thick,->] (-2.36,1.37)--(-2.60,0.95);
\draw[magenta,very thick,->] (-1.86,-0.92)--(-1.86,-1.40);\draw[magenta,very thick,->] (-1.86,-0.34)--(-1.86,-0.82);\draw[magenta,very thick,->] (-1.86,0.24)--(-1.86,-0.24);\draw[magenta,very thick,->] (-1.86,0.82)--(-1.86,0.34);\draw[magenta,very thick,->] (-1.86,1.40)--(-1.86,0.92);
\draw[magenta,very thick,->] (-1.24,-0.92)--(-1.24,-1.40);\draw[magenta,very thick,->] (-1.24,-0.34)--(-1.24,-0.82);\draw[magenta,very thick,->] (-1.24,0.24)--(-1.24,-0.24);\draw[magenta,very thick,->] (-1.24,0.82)--(-1.24,0.34);\draw[magenta,very thick,->] (-1.24,1.40)--(-1.24,0.92);
\draw[magenta,very thick,->] (-0.62,-0.92)--(-0.62,-1.40);\draw[magenta,very thick,->] (-0.62,-0.34)--(-0.62,-0.82);\draw[magenta,very thick,->] (-0.62,0.24)--(-0.62,-0.24);\draw[magenta,very thick,->] (-0.62,0.82)--(-0.62,0.34);\draw[magenta,very thick,->] (-0.62,1.40)--(-0.62,0.92);
\draw[magenta,very thick,->] (0.00,-0.92)--(-0.00,-1.40);\draw[magenta,very thick,->] (0.00,-0.34)--(-0.00,-0.82);\draw[magenta,very thick,->] (0.00,0.24)--(-0.00,-0.24);\draw[magenta,very thick,->] (0.00,0.82)--(-0.00,0.34);\draw[magenta,very thick,->] (0.00,1.40)--(-0.00,0.92);
\draw[magenta,very thick,->] (0.62,-0.92)--(0.62,-1.40);\draw[magenta,very thick,->] (0.62,-0.34)--(0.62,-0.82);\draw[magenta,very thick,->] (0.62,0.24)--(0.62,-0.24);\draw[magenta,very thick,->] (0.62,0.82)--(0.62,0.34);\draw[magenta,very thick,->] (0.62,1.40)--(0.62,0.92);
\draw[magenta,very thick,->] (1.24,-0.92)--(1.24,-1.40);\draw[magenta,very thick,->] (1.24,-0.34)--(1.24,-0.82);\draw[magenta,very thick,->] (1.24,0.24)--(1.24,-0.24);\draw[magenta,very thick,->] (1.24,0.82)--(1.24,0.34);\draw[magenta,very thick,->] (1.24,1.40)--(1.24,0.92);
\draw[magenta,very thick,->] (1.86,-0.92)--(1.86,-1.40);\draw[magenta,very thick,->] (1.86,-0.34)--(1.86,-0.82);\draw[magenta,very thick,->] (1.86,0.24)--(1.86,-0.24);\draw[magenta,very thick,->] (1.86,0.82)--(1.86,0.34);\draw[magenta,very thick,->] (1.86,1.40)--(1.86,0.92);
\draw[blue,thick,->] (2.60,-0.95)--(2.36,-1.37);\draw[blue,thick,->] (2.60,-0.37)--(2.36,-0.79);\draw[blue,thick,->] (2.60,0.21)--(2.36,-0.21);\draw[blue,thick,->] (2.60,0.79)--(2.36,0.37);\draw[blue,thick,->] (2.60,1.37)--(2.36,0.95);
\draw[blue,thick,->] (3.31,-1.04)--(2.89,-1.28);\draw[blue,thick,->] (3.31,-0.46)--(2.89,-0.70);\draw[blue,thick,->] (3.31,0.12)--(2.89,-0.12);\draw[blue,thick,->] (3.31,0.70)--(2.89,0.46);\draw[blue,thick,->] (3.31,1.28)--(2.89,1.04);
\draw[blue,thick,->] (3.96,-1.16)--(3.48,-1.16);\draw[blue,thick,->] (3.96,-0.58)--(3.48,-0.58);\draw[blue,thick,->] (3.96,-0.00)--(3.48,0.00);\draw[blue,thick,->] (3.96,0.58)--(3.48,0.58);\draw[blue,thick,->] (3.96,1.16)--(3.48,1.16);
\draw[blue,thick,->] (4.55,-1.28)--(4.13,-1.04);\draw[blue,thick,->] (4.55,-0.70)--(4.13,-0.46);\draw[blue,thick,->] (4.55,-0.12)--(4.13,0.12);\draw[blue,thick,->] (4.55,0.46)--(4.13,0.70);\draw[blue,thick,->] (4.55,1.04)--(4.13,1.28);
\draw[blue,thick,->] (5.08,-1.37)--(4.84,-0.95);\draw[blue,thick,->] (5.08,-0.79)--(4.84,-0.37);\draw[blue,thick,->] (5.08,-0.21)--(4.84,0.21);\draw[blue,thick,->] (5.08,0.37)--(4.84,0.79);\draw[blue,thick,->] (5.08,0.95)--(4.84,1.37);
\draw[brown,thick,->] (5.58,-1.40)--(5.58,-0.92);\draw[brown,thick,->] (5.58,-0.82)--(5.58,-0.34);\draw[brown,thick,->] (5.58,-0.24)--(5.58,0.24);\draw[brown,thick,->] (5.58,0.34)--(5.58,0.82);\draw[brown,thick,->] (5.58,0.92)--(5.58,1.40);
\draw[brown,thick,->] (6.20,-1.40)--(6.20,-0.92);\draw[brown,thick,->] (6.20,-0.82)--(6.20,-0.34);\draw[brown,thick,->] (6.20,-0.24)--(6.20,0.24);\draw[brown,thick,->] (6.20,0.34)--(6.20,0.82);\draw[brown,thick,->] (6.20,0.92)--(6.20,1.40);
\draw[gray,<->] (-2.1,-1.65)--(2.1,-1.65) node[midway,below] {\small $l$};
\end{tikzpicture}

\smallskip

{\footnotesize The spins of a region (magenta) turn together, and outside they come back slowly to the initial direction.}
\end{center}

This is an argument about energies, which was made rigorous in \cite{awe}, and then in \cite{agl} for quantum systems, by comparing free energies. For classical spins, explicit bounds were found in \cite{dhp}. In dimension $D\leq3$, with independent Gaussian fields, and with $L$ being the size of the system, the average of the spins in a box of size $l=\min(h^{-1/2},L)$ is there at most a constant times $l^{D/2-2}$. Here is what happens for our spins:

\begin{theorem}
Assume that the vectors $g_x$ are independent, and Gaussian, with average $0$, and with independent components of variance $\varepsilon^2$. Then for $0<h\leq|J|$, at any temperature, including $0$, and for any $p$, we have
$$m(h)\leq\frac{240\,|J|}{\varepsilon}\left(\frac{h}{|J|}\right)^{1/4}$$
provided that the box has size $N\geq8\sqrt{|J|/h}$.
\end{theorem}

\begin{proof}
We follow \cite{dhp}, with the rotations of the quantum spins being as in \cite{agl}. By continuity we can assume $T>0$. Let $F^h(g)$ be the free energy of the whole box, for given places and fields. We fix a cube $Q$ of side $l$, and we denote by $g_Q$ the fields in $Q$. We consider the following function of $g_Q$, where the average is over the places, and over the fields outside $Q$:
$$G(g_Q)=\left<F^h(g)-F^{-h}(g)\right>$$

(1) We prove first that $G$ has big fluctuations. The derivative of $F^h$ with respect to the component of $g_x$ along $e$ is minus the thermal average of the component of $S_x$ along $e$. By rotating everything, the average of this quantity for $-h$ is the opposite of the one for $h$. So for $x\in Q$, by integrating by parts, we have
$$\left<G\cdot(g_x\cdot e)\right>=\varepsilon^2\left<\frac{\partial G}{\partial(g_x\cdot e)}\right>=-2\varepsilon^2m(h)$$
The $l^3$ variables $(g_x\cdot e)/\varepsilon$ with $x\in Q$ being orthonormal, the Bessel inequality gives
$$\left<G^2\right>\geq4\varepsilon^2m(h)^2l^3$$

(2) We prove now that $G$ is small. We use on $\mathbb Z^3$ the distance given by the maximum of the coordinates, for which the 12 neighbors are at distance 1. Let $\theta_x=\pi\min(1,d(x,Q)/l)$, and let $R_x$ be the rotation of angle $\theta_x$ around an axis orthogonal to $e$. This is the identity in $Q$, and it sends $e$ to $-e$ at distance $\geq l$. Since the law of the fields is invariant under rotations, in the average defining $G$ we can replace in $F^{-h}(g)$ the vectors $g_x$ with $R_xg_x$. Then we can turn the spins too, by using the unitary operator which sends each $S_x$ to $R_xS_x$, and which does not change the free energy. The terms $S_xg_x$ are now the initial ones. The terms with $h$ become those of $F^h$ at distance $\geq l$, and at the other atoms, which are at most $27l^3$, they differ from them by operators of norm at most $h$. Finally, with $\delta=\theta_y-\theta_x$, and with $a$ being the axis, the couplings become
$$S_x\cdot R_x^{-1}R_yS_y=S_xS_y-(1-\cos\delta)\left(S_xS_y-(S_xa)(S_ya)\right)\pm\sin\delta\,(S_x\times S_y)\cdot a$$
So, the new energy is $H^h+K+A$, with $A$ being the sum of the terms with $\sin\delta$ and $\sin\theta_x$, and with $K$ being the rest. We can do the same with $-\theta_x$ instead of $\theta_x$, and the energy is then $H^h+K-A$. But the free energy is a concave function of the energy operator, and so the half-sum of these 2 free energies is at most the one of $H^h+K$, which is at most $F^h(g)+||K||$. By averaging we obtain $-G\leq||K||$, and by exchanging $h,-h$ we obtain $|G|\leq||K||$.

(3) It remains to estimate $||K||$. The operator $S_xS_y-(S_xa)(S_ya)$ has norm $1/2$, and $1-\cos\delta\leq\delta^2/2\leq\pi^2/2l^2$. The bonds with $\delta\neq0$ are between atoms at distance $\leq l$ from $Q$, so there are at most $6\cdot27l^3$ of them. Thus, we have
$$||K||\leq27l^3h+162\,l^3\cdot\frac{\pi^2|J|}{4l^2}\leq27l^3h+400\,l|J|$$
By comparing with (1) we obtain $2\varepsilon m(h)\leq27l^{3/2}h+400\,l^{-1/2}|J|$. Now let us choose $l$ between $\sqrt{|J|/h}$ and $2\sqrt{|J|/h}$. The right term is at most $(27\cdot2^{3/2}+400)|J|^{3/4}h^{1/4}$, and this gives the result.
\end{proof}

The program {\tt check\_twist.py} tests the inequality in (2), for 6 spins with random bonds, fields and angles. The difference with \cite{dhp} is in step (1), where we use the Bessel inequality for the fields at all the atoms of $Q$, instead of the law of their average, and in the fact that the places are random. On the other hand, we use periodic conditions, while in \cite{dhp} there is also a bound for all the boundary conditions at the same time, with exponent $1/10$. We do not know if $1/4$ is the best exponent, and according to \cite{dhp} even the behavior of the classical model at low temperature, in a weak random field, is not clear.

The above result holds for both signs of $J$, and the only thing which matters is the invariance under rotations. Without random fields there is no contradiction with the order, because for $\varepsilon=0$ the bound is empty. In dimension $D$ the same proof gives a bound of order $h^{1-D/4}$, so the argument works for $D<4$, and for $D=4$ one needs the finer methods in \cite{agl}, \cite{awe}, \cite{dhp}.

For the iron the fields of different nuclei are not independent, because they come from the same sources. So, we need a second version of the above result:

\begin{theorem}
The same holds, with a constant depending on $J,\varepsilon,f$, when the random fields are
$$g_x=\varepsilon\sum_yf(x-y)\eta_y$$
with $\eta_y\in\mathbb R^3$ being independent Gaussian vectors, with average $0$, and with independent components of variance $1$, provided that we have $\sum_r|f(r)||r|^2<\infty$ and $\gamma=\sum_rf(r)\neq0$.
\end{theorem}

\begin{proof}
We follow the previous proof, with $\eta$ playing the role of $g$, and with $G$ being now a function of the vectors $\eta_y$ with $y\in Q$. The derivative of $F^h$ with respect to $\eta_y\cdot e$ is minus the sum over $x$ of $\varepsilon f(x-y)$ times the average of $S_x\cdot e$, so its average is $-\varepsilon\gamma m(h)$, and as before we obtain
$$\left<G^2\right>\geq4\varepsilon^2\gamma^2m(h)^2l^3$$
In the other sense, we turn $\eta_y$ and $S_x$ by the angles $\theta_y$ and $\theta_x$. The terms $S_x\cdot\eta_y$ become $S_x\cdot R_x^{-1}R_y\eta_y$, and as before the part with $\sin\delta$ changes its sign with $\theta$, and the part with $1-\cos\delta$ goes to $K$. This adds to $||K||$ at most the following quantity, with the sum being over the pairs with $\theta_x\neq\theta_y$:
$$\frac\varepsilon2\sum_{x,y}|f(x-y)|\,\frac{\pi^2|x-y|^2}{2l^2}\,||\eta_y||$$
For these pairs, one of the points $x,y$ is at distance $<l$ from $Q$. Now $|G|$ is at most the average of $||K||$ over the sources outside $Q$, and the square root of the average of the square of this sum is at most $C_f\varepsilon l$, with $C_f$ being a constant times $\sum_r|f(r)||r|^2$. By the triangle inequality we have
$$2\varepsilon|\gamma|m(h)l^{3/2}\leq27l^3h+(400|J|+C_f\varepsilon)l$$
and with $l$ of order $h^{-1/2}$ we obtain a bound of order $h^{1/4}$, as claimed.
\end{proof}

The condition on $f$ holds when $f$ has finite range, or decreases fast. The field of the iron, that we will use later, decreases only as $1/r^3$ in a perfect metal, and there one must cut it at a big distance, as the one traveled by an electron between 2 collisions.

Also, the Gaussian law was used for integrating by parts. This is reasonable for the sum of many small contributions, but the sources here are the atoms of iron, which are at random places, and have a moment of fixed size. For fields which are independent, much more general laws are allowed in \cite{agl}.

When the places of the sources are random too, what the above method controls is the average of the spins around the sources, and not the average of all the spins. However, at $T>0$ we can go further, by looking at what happens when adding one weak source:

\begin{theorem}
Assume that each atom is a source with probability $q>0$, independently, and independently of the spins, with moments $\eta_y$ which are Gaussian as above, and with the same assumptions on $f$. Then at any fixed $T>0$ we have $m(h)\leq C_Th^{1/14}$ for $h$ small, in the limit of big boxes.
\end{theorem}

\begin{proof}
Let $\mu=(1-q)\delta_0+q\nu$, with $\nu$ being the law of $\eta_y$, and let $a(u)$ be the average of $F^h-F^{-h}$ when the source at a given atom $y$ has moment $u\in\mathbb R^3$, over everything else. By invariance under rotations we have $a(0)=0$, and the integral of $a$ with respect to $\mu$ is 0.

(1) The functions $a$ of the different sources in $Q$ are independent, with average 0, and are projections of $G$. The estimate of $G$ being the same as before, $l^3$ times the integral of $a^2$ with respect to $\mu$ is at most a constant times $l^2$, and with $l$ of order $h^{-1/2}$ we obtain $||a||\leq Ch^{1/4}$, in $L^2(\nu)$.

(2) As before, the average of the derivative $\partial_ea$ with respect to $\mu$ is $-2\varepsilon\gamma m(h)$. Its part coming from $\nu$ is at most $||a||$, when integrating by parts. So, it remains to estimate $\partial_ea(0)$.

(3) The second derivatives of the free energy with respect to $u$ are at most $1/T$ times the square of the norm of $\varepsilon\sum_xf(x-y)S_x$, so they are bounded, and we have $a(u)=u\cdot\nabla a(0)+O(|u|^2)$. Let us multiply this by $u\cdot e$, and integrate with respect to $\nu$ over the ball $|u|\leq b$, with $b\leq1$. By symmetry the first term gives $\partial_ea(0)$ times a quantity of order $b^5$, the error is of order $b^6$, and by the Cauchy-Schwarz inequality the left term is at most of order $h^{1/4}b^{5/2}$. Thus
$$|\partial_ea(0)|\leq C_T(h^{1/4}b^{-5/2}+b)$$
and with $b=h^{1/14}$ we obtain the result.
\end{proof}

At $T=0$ this does not hold, at least when $f$ has finite range. Indeed, there is a positive probability for an atom to have a spin, with no spin around it, and with no source acting on it, and this spin follows any field $h$, no matter how small it is. Of course, this has nothing to do with the order. There is also a second problem, coming from the Gaussian law. Here is what can be said about other laws, without explicit bounds:

\begin{theorem}
Assume that the sources are as in Theorem $6.3$, with $0<q\leq1$, but with the law of the moments $\eta_y$ being any law which is invariant under rotations, with finite variance, and such that the possible sizes $|\eta_y|$ have an accumulation point. Then at any $T>0$ we have $m(h)\to0$ when $h\to0$, in the limit of big boxes.
\end{theorem}

\begin{proof}
Let $\mu$ be the law of a source, including the value $0$ when it is absent, and let $a(u)$ be as before, for any $u\in\mathbb R^3$. As in step (1) above we have $a\to0$ in $L^2(\mu)$, when $h\to0$ and the box has size at least $8\sqrt{|J|/h}$.

Changing $u$ into $u+z$ adds to the energy an operator of norm at most $c|z|$, with $c$ depending only on $\varepsilon,f$. By expanding the exponential, this changes the partition function by a factor which is at distance at most $e^{c|z|/T}-1$ from 1, and this holds for complex $z$ too. So for $|z|\leq T\ln(3/2)/c$ the free energies can be continued to complex $z$, and with $a(0)=0$ we obtain that the functions $a$ are analytic, and bounded on a complex neighborhood of any ball, uniformly in $h$ and in the size of the box. Thus, from any sequence we can extract a subsequence such that $a$ converges, together with its derivatives, uniformly on any ball, to an analytic function $a_0$.

This function vanishes for all the possible values of the moments, and these form spheres, whose radii have an accumulation point. So on each line passing through 0 the function $a_0$ is analytic, and its zeros have an accumulation point, and we obtain $a_0=0$. Thus $\partial_ea\to0$, uniformly on any ball, and since $|\partial_ea|\leq2c$, the average of $\partial_ea$ with respect to $\mu$, which is $-2\varepsilon\gamma m(h)$, goes to 0 too.
\end{proof}

This applies for instance when the size of the moments has a density on some interval, no matter how small. But when the size takes only finitely many values the proof stops, because an analytic function can vanish on a few spheres, and have there a nonzero derivative in the radial direction. So for the iron, whose moments should all have the same size, we are left with the following question:

\begin{question}
Do we have $m(h)\to0$ at $T>0$ for sources at random places, with small concentration, and with moments of exactly the same size, in random directions?
\end{question}

One can also ask about the part of the energy which depends on the direction, which is not invariant under rotations. In a full crystal its effect on the uniform order is small, because of the cubic symmetry. But at random places this part, measured by $B$, gives to each region a preferred axis, which is random, and effects of this type were predicted to destroy the order in dimension 3, even without iron \cite{ppr}. We will see in section 7 that for the enriched metal this effect should be very small, but not for the natural one. So we are led to a second question:

\begin{question}
What is the order of the spins $1/2$ at random places, in the limit of big samples, when the magnetic forces are taken into account?
\end{question}

\section{Domains and the purity}

Let us compute now the field of the iron. In \cite{whr} the heat capacity, which is bigger than expected, was explained by a field around each atom of iron given by
$$B(r)=\alpha\,\frac{e^{-1.75\,k_Fr}}{r}+\beta\,\frac{\sin(2k_Fr)-2k_Fr\cos(2k_Fr)}{(2k_Fr)^4}$$
with $\alpha=4.0\cdot10^{-5}$ T$\,$m and $\beta=9.3\cdot10^3$ T, the errors being of about 20\%. At big distance this oscillates, and decreases as $1/r^3$, with the amplitude being 5 mT at a distance of 8 lattice parameters. We can add the fields of all the atoms of iron, with random places and random directions, and this is done by the program {\tt iron.py}, with 400 atoms of iron in average around each nucleus, and with none at distance less than $d$. Here are the results, for the median of the field on the nuclei, and with $J$ being 0.44 mT:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
iron, parts per million&1&2.3&11&41\\
\hline
distance between the atoms of iron (\AA)&247&187&111&72\\
\hline
median field on the nuclei (mT)&0.05&0.11&0.54&2.0\\
\hline
nuclei with field bigger than $|J|$&6\%&14\%&59\%&96\%\\
\hline
\end{tabular}
\end{center}

Here is the whole picture, with the coupling marked by a line:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(10.60,0) node[right] {\small $b$ (mT)};\draw[->] (0,0)--(0,3.95) node[above] {\small };
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0.01};\draw (3.400,0)--(3.400,-.08) node[below] {\footnotesize 0.1};\draw (6.800,0)--(6.800,-.08) node[below] {\footnotesize 1};\draw (10.200,0)--(10.200,-.08) node[below] {\footnotesize 10};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0};\draw (0,1.800)--(-.08,1.800) node[left] {\footnotesize 0.5};\draw (0,3.600)--(-.08,3.600) node[left] {\footnotesize 1};
\draw[brown,thick] plot coordinates {(0.000,3.480) (0.208,3.425) (0.416,3.355) (0.624,3.257) (0.833,3.151) (1.041,3.023) (1.249,2.888) (1.457,2.705) (1.665,2.492) (1.873,2.277) (2.082,2.072) (2.290,1.872) (2.498,1.679) (2.706,1.495) (2.914,1.315) (3.122,1.154) (3.331,1.018) (3.539,0.911) (3.747,0.787) (3.955,0.688) (4.163,0.586) (4.371,0.515) (4.580,0.443) (4.788,0.376) (4.996,0.323) (5.204,0.285) (5.412,0.256) (5.620,0.222) (5.829,0.197) (6.037,0.173) (6.245,0.148) (6.453,0.121) (6.661,0.105) (6.869,0.090) (7.078,0.079) (7.286,0.071) (7.494,0.061) (7.702,0.052) (7.910,0.046) (8.118,0.040) (8.327,0.031) (8.535,0.030) (8.743,0.026) (8.951,0.022) (9.159,0.021) (9.367,0.018) (9.576,0.017) (9.784,0.015) (9.992,0.013) (10.200,0.011)};
\draw[magenta,very thick] plot coordinates {(0.000,3.600) (0.208,3.600) (0.416,3.600) (0.624,3.600) (0.833,3.600) (1.041,3.599) (1.249,3.598) (1.457,3.596) (1.665,3.596) (1.873,3.593) (2.082,3.591) (2.290,3.586) (2.498,3.578) (2.706,3.567) (2.914,3.552) (3.122,3.539) (3.331,3.511) (3.539,3.473) (3.747,3.416) (3.955,3.346) (4.163,3.263) (4.371,3.161) (4.580,3.022) (4.788,2.857) (4.996,2.663) (5.204,2.472) (5.412,2.270) (5.620,2.063) (5.829,1.852) (6.037,1.646) (6.245,1.448) (6.453,1.277) (6.661,1.130) (6.869,0.990) (7.078,0.856) (7.286,0.738) (7.494,0.647) (7.702,0.567) (7.910,0.490) (8.118,0.425) (8.327,0.372) (8.535,0.319) (8.743,0.266) (8.951,0.230) (9.159,0.201) (9.367,0.173) (9.576,0.152) (9.784,0.130) (9.992,0.109) (10.200,0.097)};
\draw[blue,thick,dashed] plot coordinates {(0.000,3.600) (0.208,3.600) (0.416,3.600) (0.624,3.600) (0.833,3.600) (1.041,3.600) (1.249,3.600) (1.457,3.600) (1.665,3.600) (1.873,3.600) (2.082,3.599) (2.290,3.599) (2.498,3.599) (2.706,3.599) (2.914,3.599) (3.122,3.599) (3.331,3.599) (3.539,3.596) (3.747,3.595) (3.955,3.593) (4.163,3.589) (4.371,3.583) (4.580,3.574) (4.788,3.558) (4.996,3.539) (5.204,3.516) (5.412,3.486) (5.620,3.440) (5.829,3.384) (6.037,3.307) (6.245,3.199) (6.453,3.065) (6.661,2.903) (6.869,2.725) (7.078,2.538) (7.286,2.321) (7.494,2.117) (7.702,1.915) (7.910,1.707) (8.118,1.525) (8.327,1.359) (8.535,1.210) (8.743,1.055) (8.951,0.926) (9.159,0.804) (9.367,0.692) (9.576,0.614) (9.784,0.530) (9.992,0.457) (10.200,0.398)};
\draw[gray] (5.588,0)--(5.588,3.60) node[above] {\small $|J|$};
\end{tikzpicture}

\smallskip

{\footnotesize Part of the nuclei where the field of the iron is bigger than $b$, for $1$ (brown), $11$ (magenta) and $41$ (blue, dashed) parts per million of iron.}
\end{center}

The numbers 11 and 41 are those in \cite{whr}. All this comes from a formula which was fitted close to the iron, and which is used here at big distances, so the numbers could be wrong by some factor. However, in the purest sample of \cite{whr} the random field of half of the nuclei is bigger than the coupling, and a collective order is not to be expected there. In \cite{whr} it was argued that the iron does not matter, because more than 80\% of the nuclei are in a field smaller than 2 mT. But 2 mT is a big field, compared to a coupling of 0.44 mT.

What about the enriched metal? The first analysis of a wire with 97\% of the isotope 195 gave 2.4 parts per million of iron \cite{sea}. But later analyses, for other samples, gave 420 parts per million for a wire, and 180 for a powder, with 97\% of the isotope 195, compared to 9.4 for a natural wire \cite{ske}, and then 105 parts per million for a sample with 94\% of the isotope 195 \cite{str}. So the existing enriched metal has probably much more iron than the natural one, and the iron must be removed.

The iron can also be related to the minimal temperature. When decreasing the external field from 370 mT to 0, starting at 102 $\mu$K, free spins in a remaining field of size $b$ end up at $102\,b/370$ $\mu$K. With $b=0.54$ mT we obtain 0.15 $\mu$K, and some of the nuclei have much bigger fields, so the measured value of 0.3 $\mu$K has the good order of magnitude. This is of course not a proof, because there can be other reasons, such as the losses discussed in section 5.

With less iron, we can have domains. Their size $l$ can be estimated as in the argument of Imry and Ma. For this purpose, we need to know how much energy is needed for turning slowly the spins, at random places. At $T=0$, and for classical spins, turning the spins by small angles $\theta_x$ costs the energy
$$\frac{|J|}{8}\sum_{(xy)}(\theta_x-\theta_y)^2$$
with the sum being over the bonds between occupied atoms. This is the energy lost by currents in a network of resistors, as noticed in \cite{hki}. So the energy is $\sigma(p)$ times the one of the full crystal, with $\sigma(p)$ being the conductance of the network, divided by the one at $p=1$. Here are the values, computed by the program {\tt stiffness.py}, with boxes of $40^3$ atoms:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
$p$&1&0.97&0.8&0.6&0.5&0.4&0.338&0.25\\
\hline
$\sigma(p)$&1&0.933&0.595&0.292&0.176&0.088&0.046&0.008\\
\hline
\end{tabular}
\end{center}

So, natural platinum is 20 times softer than the enriched one. We can now estimate the domains:

\begin{proposition}
For classical spins at $T=0$, and with independent random fields, having average $0$ and variance $b^2$ in each direction, in units of energy, the cost of turning the spins by an angle $\pi$ over the distance $l$, and the typical energy won in this way, are equal when
$$l=\left(\frac{\sqrt2\,\pi^2\sigma(p)|J|}{2b\sqrt{\sqrt2\,p}}\right)^2$$
with $l$ being in units of the distance $d$ between neighbors.
\end{proposition}

\begin{proof}
In the full crystal, when the angle increases by $q$ for each distance $d$, the sum of $(\theta_x-\theta_y)^2$ over the 6 bonds of an atom is $2q^2$ in average, by cubic symmetry, so the energy per atom is $|J|q^2/4$. In a cube of side $l$ there are $\sqrt2\,l^3$ atoms. With $q=\pi/l$ the cost is thus $\sqrt2\,l\,\pi^2\sigma(p)|J|/4$. On the other hand, there are $\sqrt2\,p\,l^3$ spins, and the typical size of the sum of the energies $\pm b/2$ is $(b/2)\sqrt{\sqrt2\,p\,l^3}$. By comparing we obtain the formula.
\end{proof}

The numerical constant here should not be taken seriously, because the shape of the domains can be different. For the iron there is one more problem, because the fields of nuclei which are close are not independent. Here is what replaces $b^2p$ in this case:

\begin{proposition}
When the field is $g_x=\sum_yf(x-y)\eta_y$, with $\sum_r|f(r)|<\infty$, with the sources $\eta_y$ being independent, with average $0$, and with variance $v$ in each direction, and with the spins being at random places, independent of the sources, the variance of the sum of the components $g_x\cdot e$ over the spins of a big cube, divided by the number of atoms, converges to
$$v\left(p(1-p)\sum_rf(r)^2+p^2\left(\sum_rf(r)\right)^2\right)$$
so for sources of fixed size, with a small concentration $q$, this is proportional to $q$.
\end{proposition}

\begin{proof}
Let $n_x\in\{0,1\}$ say if $x$ is occupied. Since the average of $n_xn_z$ is $p^2$ for $x\neq z$, and is $p$ for $x=z$, the variance in the statement is $v$ times the sum over $y$ of
$$p(1-p)\sum_xf(x-y)^2+p^2\left(\sum_xf(x-y)\right)^2$$
with the sums being over the atoms $x$ of the cube. For most of the atoms $y$ of a big cube the sums are close to those over the whole crystal, and this gives the result. For unit vectors in random directions, present with probability $q$, we have $v=q/3$.
\end{proof}

For the iron, close to each atom the field is much bigger than the coupling, and the spins there just follow this atom, no matter what the other ones do. There are at most $6.4\cdot10^4$ such spins for each atom of iron, which means 6\% of them at 1 part per million, and up to half of them at 11 parts per million. So at 11 parts per million there is not much room for domains, and for less iron we can use the above formula, with these strong fields being replaced by smaller ones. The problem is that $f$ oscillates, and the result depends very much on how this is done. The program {\tt domains.py} uses 18 ways of doing it. At 1 part per million we obtain for the metal with 97\% of the isotope 195 domains of size at least $2500\,d=0.7\ \mu$m, and most of the values are much bigger, while for natural platinum the values are between $10\,d$ and $3000\,d$. When using the same function $f$, and when the first term in Proposition 7.2 is the main one, we can be more precise, because the size is proportional to $\sigma(p)^2/p(1-p)$, or to $\sigma(p)^2/p^2$ for the second term. Since $\sigma(p)^2$ is multiplied by 400 between the 2 metals, the domains of the enriched one are bigger by a factor at least 50, for the same quantity of iron. The size is inversely proportional to the quantity of iron, in this approximation.

There is one more limit for the domains, which is there even without iron, coming from the part of the energy which depends on the direction. When all the spins are parallel, with direction $u$, this energy depends on $u$, in a way which changes from one region to another, because of the random places:

\begin{proposition}
For parallel spins $1/2$ at random places, the part of the energy of the first neighbors which depends on the direction has average $0$, and its variance, divided by the number of atoms, and averaged over the directions, is
$$w^2=\frac{3B^2}{10}\,p^2(1-p)^2$$
so with $|B|=0.655$ kHz we have $w=0.080$ kHz for natural platinum, and $w=0.010$ kHz for the metal with $97\%$ of the isotope $195$.
\end{proposition}

\begin{proof}
With $n_x\in\{0,1\}$ saying if $x$ is occupied, the energy is the sum over the pairs of neighbors of
$$\frac B4\,n_xn_y(1-3\cos^2\theta_{xy})$$
where $\theta_{xy}$ is the angle between the bond and $u$. Let us write $n_x=p+\nu_x$. The sum of $1-3\cos^2\theta_{xy}$ over the 12 neighbors $y$ of $x$ is 0, by cubic symmetry, so only the terms with $\nu_x\nu_y$ remain. These terms have average 0, and are not correlated for different bonds, with the variance of $\nu_x\nu_y$ being $p^2(1-p)^2$. There are 6 bonds for each atom, and the average over $u$ of $(1-3\cos^2\theta)^2$ is $4/5$, so we obtain $w^2=6\cdot(4/5)\cdot(B/4)^2p^2(1-p)^2$.
\end{proof}

The program {\tt axes.py} checks this formula, and computes the contribution of the other neighbors, which increases $w$ by less than 2\%. We can now compare, as in the proof of Proposition 7.1, the energy won by choosing the best direction, which is about $w\sqrt{\sqrt2\,l^3}$, with the cost $\sqrt2\,l\,\pi^2\sigma(p)|J|/4$. They are equal for $l=45\,d=12$ nm for natural platinum, and for $l=0.3$ mm for the metal with 97\% of the isotope 195.

This is not a bound, but an order of magnitude, because the domains can choose their shape, and because the spins are not exactly parallel. However, the difference between the 2 metals is big. In natural platinum, no matter how pure, we expect domains having sizes of order 10 nanometers, containing some $10^4$ or $10^5$ spins, and in the enriched metal this effect is negligible, and only the iron matters.

To summarize, the enriched metal is much better, for 2 reasons. It needs less cooling, as seen in section 5, and its domains are much bigger, because it is harder to turn the spins. With one part per million of iron the domains should contain more than $10^{10}$ spins, and for all practical purposes this would be an ordered magnet. But the existing samples have probably 100 times more iron than this. For reducing the contamination, it is suggested in \cite{ske} to use powders, or to prepare the bulk samples again. In copper the problem was similar, and the iron was made harmless by heating the metal in a bit of oxygen \cite{huk}. In platinum this is probably more difficult.

\section{The sign of the coupling}

We have assumed so far that $J<0$. Let us see first what happens for $J>0$. The spins of the nuclei, when they are not in contact with the electrons, have finitely many states, so they can have a negative temperature. This is obtained by reversing the field quickly, when the spins are parallel to it, and it was done for silver in \cite{hnv}. Here is the consequence:

\begin{theorem}
The state of equilibrium at temperature $T<0$, for the coupling $J$, is the one at temperature $|T|$, for the coupling $-J$, and with the fields reversed. Thus for $J>0$ the theorems in sections $3$ and $4$ hold at negative temperatures, with $T$ replaced by $|T|$, and the bounds in section $6$ hold for $|m(h)|$, for any sign of $J$, and of $T$.
\end{theorem}

\begin{proof}
The state $e^{-H/T}/Z$ with $T<0$ is the one of the energy $-H$ at temperature $|T|$, and $-H$ has coupling $-J$, and opposite fields. The entropy is the one of the state, so it does not change. For the last assertion, the theorems in section 6 were proved for any $J\neq0$, and the reversed random fields have the same law.
\end{proof}

In particular, for $J>0$, and with this coupling only, natural platinum should have a uniform order at temperatures between about $-0.047$ $\mu$K and 0. The entropy to be removed is the same, so in ideal conditions this needs the same initial field as before.

For doing this experiment the field must be reversed in a time which is short compared to $T_2\simeq1$ ms, because what must be reversed are the spins with respect to the field, and then everything must be faster than the contact with the electrons, where the time is $\kappa/T_e$, as discussed in section 5. At $T_e=0.1$ mK this is a few minutes, for a very pure metal, which is shorter than for silver, but not too short. Once again, the iron must be removed.

Now what is the sign of $J$? As seen in section 1, the frequencies in the echo are $J+B(1-3\cos^2\theta)$. When changing the signs of both $J$ and $B$ nothing changes, but when changing only the sign of $J$ the echo changes, because the average over the directions of $1-3\cos^2\theta$ is 0, but not the one of its cube. In a crystal the effect is quite big:

\begin{proposition}
When the field is along an axis of the cube, the $12$ neighbors have
$$|f|=|J+B|\ {\rm for}\ 4\ {\rm neighbors}\quad,\quad|f|=|J-B/2|\ {\rm for}\ 8\ {\rm neighbors}$$
so with $|J|=4.0$ and $|B|=0.655$ kHz the frequency of these $8$ neighbors is $3.67$ kHz for $J/B>0$, and $4.33$ kHz for $J/B<0$.
\end{proposition}

\begin{proof}
The neighbors are in the directions $(\pm1,\pm1,0)/\sqrt2$, and the other ones obtained by permuting the coordinates. When the field is $(1,0,0)$, we have $\cos^2\theta=0$ for 4 of them, and $\cos^2\theta=1/2$ for the other 8, and this gives the result.
\end{proof}

For seeing this well it is better to have less spins, because then the echo does not go to 0. Here is what we obtain for $p=0.1$, which corresponds to 70\% of gold, or to a metal which is poor in the isotope 195:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(11.44,0) node[right] {\small $2\tau$ (ms)};\draw[->] (0,0)--(0,3.95) node[above] {\small $E$};
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0};\draw (1.840,0)--(1.840,-.08) node[below] {\footnotesize 0.2};\draw (3.680,0)--(3.680,-.08) node[below] {\footnotesize 0.4};\draw (5.520,0)--(5.520,-.08) node[below] {\footnotesize 0.6};\draw (7.360,0)--(7.360,-.08) node[below] {\footnotesize 0.8};\draw (9.200,0)--(9.200,-.08) node[below] {\footnotesize 1};\draw (11.040,0)--(11.040,-.08) node[below] {\footnotesize 1.2};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0};\draw (0,1.800)--(-.08,1.800) node[left] {\footnotesize 0.5};\draw (0,3.600)--(-.08,3.600) node[left] {\footnotesize 1};
\draw[blue,thick,dashed] plot coordinates {(0.000,3.600) (0.092,3.566) (0.184,3.465) (0.276,3.304) (0.368,3.095) (0.460,2.848) (0.552,2.579) (0.644,2.301) (0.736,2.024) (0.828,1.760) (0.920,1.516) (1.012,1.295) (1.104,1.101) (1.196,0.933) (1.288,0.791) (1.380,0.672) (1.472,0.574) (1.564,0.495) (1.656,0.432) (1.748,0.382) (1.840,0.343) (1.932,0.314) (2.024,0.293) (2.116,0.280) (2.208,0.273) (2.300,0.273) (2.392,0.278) (2.484,0.290) (2.576,0.308) (2.668,0.334) (2.760,0.368) (2.852,0.412) (2.944,0.466) (3.036,0.533) (3.128,0.613) (3.220,0.709) (3.312,0.821) (3.404,0.951) (3.496,1.098) (3.588,1.261) (3.680,1.438) (3.772,1.625) (3.864,1.818) (3.956,2.009) (4.048,2.190) (4.140,2.353) (4.232,2.491) (4.324,2.595) (4.416,2.660) (4.508,2.682) (4.600,2.660) (4.692,2.596) (4.784,2.494) (4.876,2.361) (4.968,2.203) (5.060,2.031) (5.152,1.851) (5.244,1.671) (5.336,1.497) (5.428,1.333) (5.520,1.183) (5.612,1.049) (5.704,0.931) (5.796,0.830) (5.888,0.744) (5.980,0.672) (6.072,0.614) (6.164,0.568) (6.256,0.532) (6.348,0.506) (6.440,0.489) (6.532,0.480) (6.624,0.479) (6.716,0.485) (6.808,0.497) (6.900,0.517) (6.992,0.544) (7.084,0.577) (7.176,0.618) (7.268,0.665) (7.360,0.719) (7.452,0.779) (7.544,0.844) (7.636,0.915) (7.728,0.989) (7.820,1.066) (7.912,1.142) (8.004,1.218) (8.096,1.289) (8.188,1.355) (8.280,1.412) (8.372,1.459) (8.464,1.494) (8.556,1.516) (8.648,1.523) (8.740,1.515) (8.832,1.492) (8.924,1.456) (9.016,1.408) (9.108,1.349) (9.200,1.283) (9.292,1.210) (9.384,1.135) (9.476,1.060) (9.568,0.985) (9.660,0.914) (9.752,0.848) (9.844,0.788) (9.936,0.735) (10.028,0.689) (10.120,0.651) (10.212,0.621) (10.304,0.598) (10.396,0.584) (10.488,0.577) (10.580,0.579) (10.672,0.588) (10.764,0.607) (10.856,0.635) (10.948,0.672) (11.040,0.720)};
\draw[magenta,very thick] plot coordinates {(0.000,3.600) (0.092,3.566) (0.184,3.465) (0.276,3.305) (0.368,3.095) (0.460,2.849) (0.552,2.580) (0.644,2.301) (0.736,2.025) (0.828,1.761) (0.920,1.517) (1.012,1.296) (1.104,1.102) (1.196,0.935) (1.288,0.793) (1.380,0.674) (1.472,0.577) (1.564,0.498) (1.656,0.434) (1.748,0.384) (1.840,0.345) (1.932,0.316) (2.024,0.295) (2.116,0.281) (2.208,0.274) (2.300,0.273) (2.392,0.277) (2.484,0.288) (2.576,0.305) (2.668,0.329) (2.760,0.361) (2.852,0.401) (2.944,0.452) (3.036,0.514) (3.128,0.590) (3.220,0.679) (3.312,0.785) (3.404,0.907) (3.496,1.045) (3.588,1.200) (3.680,1.369) (3.772,1.549) (3.864,1.736) (3.956,1.923) (4.048,2.104) (4.140,2.271) (4.232,2.417) (4.324,2.533) (4.416,2.614) (4.508,2.657) (4.600,2.660) (4.692,2.622) (4.784,2.549) (4.876,2.444) (4.968,2.315) (5.060,2.167) (5.152,2.009) (5.244,1.848) (5.336,1.688) (5.428,1.534) (5.520,1.390) (5.612,1.258) (5.704,1.139) (5.796,1.034) (5.888,0.941) (5.980,0.861) (6.072,0.792) (6.164,0.733) (6.256,0.683) (6.348,0.641) (6.440,0.607) (6.532,0.578) (6.624,0.556) (6.716,0.538) (6.808,0.526) (6.900,0.517) (6.992,0.513) (7.084,0.512) (7.176,0.515) (7.268,0.522) (7.360,0.533) (7.452,0.548) (7.544,0.566) (7.636,0.589) (7.728,0.616) (7.820,0.647) (7.912,0.681) (8.004,0.720) (8.096,0.761) (8.188,0.806) (8.280,0.853) (8.372,0.902) (8.464,0.951) (8.556,1.001) (8.648,1.049) (8.740,1.096) (8.832,1.140) (8.924,1.181) (9.016,1.218) (9.108,1.252) (9.200,1.283) (9.292,1.310) (9.384,1.335) (9.476,1.358) (9.568,1.381) (9.660,1.403) (9.752,1.425) (9.844,1.447) (9.936,1.471) (10.028,1.494) (10.120,1.518) (10.212,1.540) (10.304,1.561) (10.396,1.577) (10.488,1.588) (10.580,1.593) (10.672,1.589) (10.764,1.575) (10.856,1.551) (10.948,1.516) (11.040,1.470)};
\end{tikzpicture}

\smallskip

{\footnotesize The echo for $p=0.1$, with the field along an axis, for $J/B>0$ (magenta) and for $J/B<0$ (blue, dashed).}
\end{center}

The first maxima are almost the same, but after one millisecond the 2 curves are opposite, with a maximum for one sign corresponding to a minimum for the other one. However, the existing measurements are for powders, where the effect is smaller. We can even say how small it is:

\begin{proposition}
For a powder, the difference between the echoes for the couplings $J,B$ and $-J,B$ is
$$E_J(t)-E_{-J}(t)=-\frac{64}{35}\,p(1-3p)JB^3(\pi t)^4+O(t^6)$$
with $t=2\tau$, and so the first term is almost $0$ for natural platinum, where $p=0.338$.
\end{proposition}

\begin{proof}
Let $c_y=1-3\cos^2\theta_y$ for the 12 neighbors. We expand the product in Proposition 1.1. The term in $t^2$ is a multiple of $\sum_y(J+Bc_y)^2$, and since $\sum_yc_y=0$, its part which is odd in $J$ is 0. At order $t^4$ we have, with $f_y=J+Bc_y$,
$$(\pi t)^4\left(\frac p{24}\sum_yf_y^4+\frac{p^2}8\sum_{y\neq z}f_y^2f_z^2\right)$$
The first sum has the odd part $4JB^3\sum_yc_y^3$, and the second one, being $(\sum_yf_y^2)^2-\sum_yf_y^4$, has the odd part $-4JB^3\sum_yc_y^3$. Thus we obtain $(p/6-p^2/2)JB^3\sum_yc_y^3$, and since the average of $c_y^3$ over the directions is $-16/35$, and there are 12 neighbors, by multiplying by 2 we obtain the result.
\end{proof}

The program {\tt check\_sign.py} checks this, and computes the difference for bigger times, up to 1.2 ms. It is at most 0.05 for natural platinum, compared to 0.25 for $p=0.1$, and 0.06 for the enriched metal. So, natural platinum is not a good choice for finding the sign of $J$, and it is better to have less spins. 

For natural platinum, and with the above values, the first maximum is at 0.49 ms in both cases, and the second one is at 0.92 ms for $J/B>0$, and at 1.09 ms for $J/B<0$. In \cite{fwe} there are 2 measured curves, for the alloy with 6\% of gold, and for the one with 70\% of gold, where the concentration of the isotope 195 among all the atoms is 0.10. We have read the points on these figures, and compared them with the formula in Proposition 1.1, for the 2 signs. This is done by the program {\tt sign.py}, with the following parameters: $|J|$, $B$, a constant part of the echo, coming from spins having the same frequency as their neighbors, and a factor $e^{-2\tau/T_2}$. For the first alloy the decay at the beginning is slower than in the theory, because many neighbors have the same frequency, as explained in \cite{afr}, and we had to use also an effective concentration. The results are as follows, with the error being the average distance to the measured points, for the logarithm of the echo in the first case, and for the echo itself in the second one:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
gold&sign of $J/B$&$|J|$ (kHz)&$|B|$ (kHz)&error\\
\hline
6\%&$+$&3.96&0.69&0.107\\
\hline
6\%&$-$&4.17&0.66&0.165\\
\hline
70\%&$+$&4.48&0.82&0.038\\
\hline
70\%&$-$&4.82&0.67&0.071\\
\hline
\end{tabular}
\end{center}

Here is the second alloy, with the 2 best curves:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(11.53,0) node[right] {\small $2\tau$ (ms)};\draw[->] (0,0)--(0,4.75) node[above] {\small $E$};
\draw (0.000,0)--(0.000,-.08) node[below] {\footnotesize 0};\draw (2.100,0)--(2.100,-.08) node[below] {\footnotesize 0.2};\draw (4.200,0)--(4.200,-.08) node[below] {\footnotesize 0.4};\draw (6.300,0)--(6.300,-.08) node[below] {\footnotesize 0.6};\draw (8.400,0)--(8.400,-.08) node[below] {\footnotesize 0.8};\draw (10.500,0)--(10.500,-.08) node[below] {\footnotesize 1};
\draw (0,0.000)--(-.08,0.000) node[left] {\footnotesize 0};\draw (0,2.200)--(-.08,2.200) node[left] {\footnotesize 0.5};\draw (0,4.400)--(-.08,4.400) node[left] {\footnotesize 1};
\draw[blue,thick,dashed] plot coordinates {(0.315,3.993) (0.420,3.707) (0.525,3.382) (0.630,3.043) (0.735,2.710) (0.840,2.400) (0.945,2.124) (1.050,1.886) (1.155,1.687) (1.260,1.526) (1.365,1.397) (1.470,1.297) (1.575,1.221) (1.680,1.164) (1.785,1.124) (1.890,1.096) (1.995,1.080) (2.100,1.073) (2.205,1.075) (2.310,1.087) (2.415,1.107) (2.520,1.138) (2.625,1.181) (2.730,1.238) (2.835,1.311) (2.940,1.403) (3.045,1.516) (3.150,1.653) (3.255,1.816) (3.360,2.004) (3.465,2.214) (3.570,2.442) (3.675,2.680) (3.780,2.917) (3.885,3.139) (3.990,3.333) (4.095,3.485) (4.200,3.586) (4.305,3.627) (4.410,3.609) (4.515,3.534) (4.620,3.412) (4.725,3.253) (4.830,3.070) (4.935,2.876) (5.040,2.680) (5.145,2.492) (5.250,2.317) (5.355,2.159) (5.460,2.020) (5.565,1.899) (5.670,1.797) (5.775,1.711) (5.880,1.640) (5.985,1.583) (6.090,1.538) (6.195,1.504) (6.300,1.479) (6.405,1.463) (6.510,1.454) (6.615,1.453) (6.720,1.459) (6.825,1.471) (6.930,1.489) (7.035,1.514) (7.140,1.545) (7.245,1.582) (7.350,1.625) (7.455,1.673) (7.560,1.727) (7.665,1.786) (7.770,1.849) (7.875,1.915) (7.980,1.983) (8.085,2.051) (8.190,2.119) (8.295,2.186) (8.400,2.251) (8.505,2.312) (8.610,2.370) (8.715,2.425) (8.820,2.475) (8.925,2.521) (9.030,2.562) (9.135,2.597) (9.240,2.626) (9.345,2.646) (9.450,2.658) (9.555,2.661) (9.660,2.654) (9.765,2.639) (9.870,2.615) (9.975,2.585) (10.080,2.549) (10.185,2.509) (10.290,2.467) (10.395,2.422) (10.500,2.376) (10.605,2.329) (10.710,2.281) (10.815,2.231) (10.920,2.181) (11.025,2.130) (11.130,2.078)};
\draw[magenta,very thick] plot coordinates {(0.315,4.050) (0.420,3.786) (0.525,3.479) (0.630,3.150) (0.735,2.819) (0.840,2.502) (0.945,2.211) (1.050,1.952) (1.155,1.729) (1.260,1.541) (1.365,1.388) (1.470,1.264) (1.575,1.167) (1.680,1.092) (1.785,1.036) (1.890,0.995) (1.995,0.967) (2.100,0.950) (2.205,0.944) (2.310,0.947) (2.415,0.959) (2.520,0.980) (2.625,1.012) (2.730,1.055) (2.835,1.111) (2.940,1.182) (3.045,1.269) (3.150,1.374) (3.255,1.499) (3.360,1.645) (3.465,1.812) (3.570,1.997) (3.675,2.197) (3.780,2.407) (3.885,2.619) (3.990,2.823) (4.095,3.009) (4.200,3.167) (4.305,3.286) (4.410,3.360) (4.515,3.385) (4.620,3.360) (4.725,3.288) (4.830,3.176) (4.935,3.034) (5.040,2.870) (5.145,2.696) (5.250,2.520) (5.355,2.350) (5.460,2.192) (5.565,2.049) (5.670,1.925) (5.775,1.820) (5.880,1.734) (5.985,1.666) (6.090,1.615) (6.195,1.580) (6.300,1.561) (6.405,1.555) (6.510,1.562) (6.615,1.582) (6.720,1.614) (6.825,1.658) (6.930,1.713) (7.035,1.780) (7.140,1.858) (7.245,1.946) (7.350,2.044) (7.455,2.149) (7.560,2.260) (7.665,2.375) (7.770,2.490) (7.875,2.602) (7.980,2.706) (8.085,2.799) (8.190,2.874) (8.295,2.929) (8.400,2.960) (8.505,2.965) (8.610,2.943) (8.715,2.895) (8.820,2.825) (8.925,2.736) (9.030,2.633) (9.135,2.522) (9.240,2.407) (9.345,2.295) (9.450,2.188) (9.555,2.091) (9.660,2.006) (9.765,1.935) (9.870,1.878) (9.975,1.836) (10.080,1.810) (10.185,1.798) (10.290,1.801) (10.395,1.819) (10.500,1.852) (10.605,1.900) (10.710,1.963) (10.815,2.041) (10.920,2.133) (11.025,2.239) (11.130,2.358)};
\fill[brown] (0.863,2.575) circle (.08);\fill[brown] (1.295,1.419) circle (.08);\fill[brown] (1.717,0.925) circle (.08);\fill[brown] (2.148,0.654) circle (.08);\fill[brown] (2.560,0.829) circle (.08);\fill[brown] (2.982,1.275) circle (.08);\fill[brown] (3.404,1.905) circle (.08);\fill[brown] (3.836,2.607) circle (.08);\fill[brown] (4.248,3.125) circle (.08);\fill[brown] (4.661,3.157) circle (.08);\fill[brown] (5.322,2.304) circle (.08);\fill[brown] (5.840,1.977) circle (.08);\fill[brown] (6.377,1.586) circle (.08);\fill[brown] (6.904,1.674) circle (.08);\fill[brown] (7.422,2.009) circle (.08);\fill[brown] (7.959,2.599) circle (.08);\fill[brown] (8.468,2.782) circle (.08);\fill[brown] (9.081,2.519) circle (.08);\fill[brown] (9.542,2.383) circle (.08);\fill[brown] (10.596,2.224) circle (.08);
\end{tikzpicture}

\smallskip

{\footnotesize The echo in the alloy with 70\% of gold: the points from \cite{fwe}, and the formula with $J/B>0$ (magenta), and with $J/B<0$ (blue, dashed).}
\end{center}

In both cases the sign $+$ is better. However, there are 2 problems. For the first alloy the effective concentration which comes out is 0.14, instead of $0.94\times0.338=0.318$, and when using 0.318 the 2 signs are equally bad, with error 0.35. For the second one the best factors $e^{-2\tau/T_2}$ are slowly increasing, with $1/T_2=-0.40$ and $-0.19$ kHz, which has no physical meaning. When asking for this factor to decrease, the errors are 0.074 for $+$, and 0.078 for $-$, and when the scale of the echo is free too, they are 0.063 and 0.078.

Thus, we have a weak evidence for $J/B>0$, which depends on the model, and not a proof. The model is simple, with only the first neighbors, the points were read on a figure, and the couplings in an alloy can be different from those in the pure metal. Regarding $B$, the usual magnetic force is 0.265 kHz, with $B>0$. So we have $B<0$ only if the part coming from the electrons has the opposite sign, and is 3 or 4 times bigger than it. So, platinum could well be an antiferromagnet, as it is the case for silver \cite{olo}. But this must be decided by new experiments, and not by looking again at the old ones, which were done for other purposes, and which gave $|J|$ with a good precision.

The simplest way to be sure is via the susceptibility, which knows the sign of $J$:

\begin{proposition}
At high temperature the susceptibility per spin is proportional to
$$\chi\simeq\frac{1}{T-\Theta}\quad,\quad\Theta=-3pJ$$
up to terms of order $1/T^3$, so with $|J|=4.0$ kHz we have $\Theta=\pm0.19$ $\mu$K for natural platinum, and $\Theta=\pm0.56$ $\mu$K for the metal with $97\%$ of the isotope $195$, with $+$ for the ferromagnet.
\end{proposition}

\begin{proof}
At first order in $1/T$ the correlation of the components $S_x^z,S_y^z$ of 2 neighbors is $-J/16T$, compared to $1/4$ for the same spin. Since each spin has in average $12p$ neighbors, we obtain $\chi=(1/4T)(1-3pJ/T+\ldots)$, which gives the result. The part of the energy which depends on the direction does not contribute, for a spherical sample, because of the cubic symmetry, and neither does the random field, at this order, because its average is 0.
\end{proof}

If there are couplings $J_{xy}$ with other neighbors, the same computation gives $\Theta=-(p/4)\sum_yJ_{xy}$, so the susceptibility sees in fact the sum of the couplings, and this is what matters for the uniform order.

In \cite{whr} it was found that the susceptibility of natural platinum follows the law of Curie, down to 0.3 $\mu$K, with the remark that $\Theta$ should be smaller than 0.3 $\mu$K. This agrees with the above value, for both signs. The temperatures there were deduced from the susceptibility itself, and the iron was present, so nothing can be said about the sign.

With the enriched metal, after removing the iron, the situation is better. At 5 $\mu$K the correction is of 11\%, in one direction or the other, and at 1.5 $\mu$K the above formula gives the susceptibility of free spins multiplied by 1.6 for a ferromagnet, and by 0.73 in the other case. Here there is no need for order, but the temperature must be measured independently. So, this is a simple experiment, in principle, and it decides what to do next. See \cite{str} for first measurements of this type, in a sample with a lot of iron.

\begin{question}
For $J>0$, what happens at positive temperatures, when the spins are at random places?
\end{question}

For $p<p_c$ there is no order, because the clusters are finite \cite{clm}. For $p=1$ the experiments with silver \cite{olo} show an antiferromagnet, at a temperature which is small compared to the couplings. In between, the random places add to the frustration. For classical Ising spins on the same crystal the simulations in \cite{whz} show a spin glass, and this possibility was mentioned in \cite{whr} too. Our permutations do not help here, because they come with signs.

In conclusion, here is what we would do. First, measure the echo of a crystal of platinum having less spins, such as an alloy with gold, or a metal with less of the isotope 195, with the field along an axis of the cube, and then the susceptibility of the enriched metal at a few microkelvins. Each of these experiments tells something about the sign of $J$. Then, take the enriched metal, reduce the iron to about one part per million, and cool it from 0.1 mK, with a field bigger than 0.40 T, by reversing the field if $J>0$. The uniform order should then appear at about 0.37 $\mu$K, or at the opposite of this temperature. After this, by mixing the enriched and the natural metals, one can follow the curves in section 4, from $p=0.97$ down to $p=0.338$. For going closer to the threshold, and seeing percolation at work, one needs platinum which is poor in the isotope 195.

\end{document}